\documentclass[11pt,a4paper,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[inner=30mm,outer=30mm,top=29mm,bottom=30mm,headheight=14pt,headsep=14pt,footskip=20pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,enumitem}
\usepackage[final]{microtype}
\usepackage{xcolor,fancyhdr}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{linkink}{RGB}{18,64,86}
\hypersetup{colorlinks=true,linkcolor=linkink,citecolor=linkink,urlcolor=linkink,
  pdfauthor={Joaquim Reizi Higuchi},
  pdftitle={Subalgebras and complements in free ortholattices and free orthomodular lattices},
  pdfsubject={Harding and Wang's Problem 4},
  pdfkeywords={ortholattice, orthomodular lattice, free algebra, Boolean subalgebra, semidistributivity},
  pdfdisplaydoctitle=true,bookmarksnumbered=true}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\two}{\mathbf{2}}
\newcommand{\nn}{\mathbb N}
\newcommand{\FO}{F_{\mathrm{OL}}}
\newcommand{\FM}{F_{\mathrm{OML}}}
\newcommand{\FL}{\mathrm{FL}}
\newcommand{\MO}{\mathrm{MO}}
\usepackage{accsupp}
\newcommand{\reltext}[2]{\mathrel{\BeginAccSupp{method=hex,unicode,ActualText=#1}#2\EndAccSupp{}}}
\newcommand{\emb}{\reltext{21AA}{\hookrightarrow}}
\newcommand{\maps}{\reltext{21A6}{\mapsto}}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{intersectiontext}{22C2}
  \pdfglyphtounicode{logicalandtext}{22C0}
  \pdfglyphtounicode{logicalortext}{22C1}
  \pdfglyphtounicode{logicalanddisplay}{22C0}
  \pdfglyphtounicode{logicalordisplay}{22C1}
  \pdfglyphtounicode{hatwide}{0302}
  \pdfglyphtounicode{bracelefttp}{23A7}
  \pdfglyphtounicode{braceleftmid}{23A8}
  \pdfglyphtounicode{braceleftbt}{23A9}
  \pdfglyphtounicode{braceex}{23AA}
\fi
\newcommand{\co}{\mathrel{\mathsf C}}
\newcommand{\Com}{\mathcal C}
\newcommand{\sdm}{\mathrm{SD}_{\wedge}}
\newcommand{\sdj}{\mathrm{SD}_{\vee}}
\newcommand{\gp}{\operatorname{gap}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\ev}{\operatorname{ev}}
\newcommand{\At}{\operatorname{At}(K)}
\newcommand{\FW}{\mathcal F}
\newcommand{\wo}[1]{\mathsf w_{#1}}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\uvec}{\mathsf U}
\newcommand{\id}[1]{\texttt{\detokenize{#1}}}
\newcommand{\refdoi}[1]{\href{https://doi.org/#1}{doi\kern.08em\texttt{:#1}}}
\newcommand{\DOI}[1]{\texttt{doi:#1}}
\newcommand{\sect}[1]{Section~\ref{#1}}
\newcommand{\lem}[1]{Lemma~\ref{#1}}
\newcommand{\thm}[1]{Theorem~\ref{#1}}
\newcommand{\prop}[1]{Proposition~\ref{#1}}
\DeclarePairedDelimiter{\abs}{\lvert}{\rvert}
\setlist[enumerate]{leftmargin=2.2em,itemsep=2pt,topsep=4pt}
\setlist[itemize]{leftmargin=1.65em,itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[1]
\begin{document}
\thispagestyle{plain}
\pdfbookmark[0]{Subalgebras and complements}{title}
\begin{center}
  {\LARGE\bfseries Subalgebras and complements in free\\[3pt]
  ortholattices and free orthomodular lattices\par}
  \vspace{12pt}
  {\large Joaquim Reizi Higuchi\par}
  \vspace{4pt}
  {\small The Open University of Japan, School of Graduate Studies,\\
  Natural and Environmental Sciences, Chiba, Japan\\[2pt]
  ORCID \texttt{0009-0006-1392-3770}\par}
\end{center}

\begin{abstract}
We answer the questions about finite subalgebras, lattice complements
and uncountable Boolean subalgebras in Problem~4 of Harding and Wang.
A finite nontrivial ortholattice embeds in a free ortholattice of rank
at least two exactly when its lattice reduct is semidistributive and
satisfies Whitman's condition, and exactly when it is projective.
In the orthomodular case, at rank at least three,
the finite subalgebras are exactly the products of a finite orthomodular
lattice with the two-element algebra. Embeddability and
projectivity already differ for an algebra with $16$ elements. A finitely
presented orthomodular lattice embeds at these ranks if and only if it
admits a homomorphism to the two-element algebra. Consequently the word problem of every
finitely presented orthomodular lattice reduces to that of the three-generated free OML. We give a pair of
lattice complements for which both proposed replacements fail in a free
ortholattice. Finally, every free orthomodular lattice of infinite
rank contains a free Boolean subalgebra of the same rank. The proof starts
from a 32-element orthomodular lattice and requires no computation. We also give a single
four-variable term for the embedding. A universal identity ensures that its values commute,
and a 216-element orthomodular lattice separates the endpoint values.
\end{abstract}
\noindent{\small\textit{2020 Mathematics Subject Classification.}
Primary 06C15, 06B25. Secondary 06E05, 08B20.}

\section{The questions and the answers}\label{sec:intro}
To embed a presented algebra in a free algebra one must find terms
that satisfy the defining equations under \emph{every} assignment
of the free generators. To distinguish two elements of the proposed
image it is enough to find \emph{one} assignment on which their
values differ. We use this distinction twice
for free orthomodular lattices, first to produce independent commuting
elements and then to embed algebras given by finite presentations.

Harding and Wang \cite[\S4, p.~8, Problem~4]{HW} ask the following.
``Obtain a better understanding of the structure of free
\textsc{ol}s and free \textsc{oml}s. In particular, what are their
finite subalgebras? In a free \textsc{ol}, if $b$ is a complement
of $a$, are $a'\vee b$ and $a'\wedge b$ also complements of $a$?
Can a free \textsc{oml} contain an uncountable Boolean subalgebra?''

These questions already appear in \cite[\S6, Problems~2--4]{BH}.
Their Problem~2 asks about an uncountable block, that is, an
uncountable maximal Boolean subalgebra. The formulations are equivalent since a chain of Boolean
subalgebras has a Boolean union, so Zorn's lemma applies. We give
the answers for each rank.

\subsection{Conventions}
An ortholattice (OL) is a bounded lattice with an order-reversing
involution $x\maps x'$ such that $x\wedge x'=0$ and $x\vee x'=1$.
An orthomodular lattice (OML) is an OL satisfying
\[
                 x\le y\quad\Longrightarrow\quad
                 y=x\vee(x'\wedge y).
\]
We use the absolute free algebras $\FO(I)$ and $\FM(I)$ in these two
varieties, writing $\FO(n)$ or $\FM(n)$ for a finite rank.

All OL and OML homomorphisms preserve the bounds, both lattice
operations and the designated orthocomplement. In particular,
a subalgebra shares the ambient unit. A lattice embedding of
\emph{ordinary reducts} need only preserve the two binary operations.
We assume the axiom of choice.

Write $\two$ for the two-element Boolean algebra and $\two^r$ for the
finite Boolean algebra with $r$ atoms. The height-two OML $\MO_n$
has $n$ designated orthocomplementary pairs of proper elements. A proper element is
one other than the bounds. In a lattice, semidistributivity means
that both
\begin{alignat*}{2}
 x\wedge y=x\wedge z&\ \Longrightarrow\ x\wedge(y\vee z)=x\wedge y
   &\qquad&(\sdm),\\
 x\vee y=x\vee z&\ \Longrightarrow\ x\vee(y\wedge z)=x\vee y
   &&(\sdj)
\end{alignat*}
hold. Whitman's condition is
\begin{equation*}\tag{W}\label{eq:W}
\begin{split}
 a\wedge b\le c\vee d\quad\Longrightarrow\quad
 &a\le c\vee d\ \text{ or }\ b\le c\vee d\\
 &\text{or }\ a\wedge b\le c\ \text{ or }\ a\wedge b\le d.
\end{split}
\end{equation*}
Let $\mathcal S$ consist of the finite nontrivial OLs satisfying these
three laws.

\begin{mainthm}[Finite subalgebras]\label{thm:A}
The following list gives exactly the finite subalgebras, up to
isomorphism, at each rank $\kappa$.
\begin{center}\normalfont\small
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}cll@{}}
\toprule
Rank & Free OL & Free OML\\
\midrule
$0$ & $\two$ & $\two$\\
$1$ & $\two,\two^2$ & $\two,\two^2$\\
$2$ & $K\in\mathcal S$ & $\two^r\ (1\le r\le6)$ or
       $\MO_2\times\two^r\ (1\le r\le4)$\\
$\ge3$ & $K\in\mathcal S$ & $M\times\two$ for an arbitrary finite OML $M$\\
\bottomrule
\end{tabular}
\end{center}
The algebra $M$ may be trivial. For $\abs I\ge3$, a finitely presented
OML $K$ embeds in $\FM(I)$ if and only if $\Hom(K,\two)\ne\varnothing$.
\end{mainthm}

\begin{mainthm}[Complements]\label{thm:B}
In $\FO(I)$ both replacements of a lattice complement always work
when $\abs I\le1$. If $\abs I\ge2$, there is a single pair $a,b$ with
\[
 a\wedge b=0,\qquad a\vee b=1,\qquad
 a\wedge(a'\vee b)\ne0,\qquad a\vee(a'\wedge b)\ne1.
\]
\end{mainthm}

For the final result write $x\co y$ if
$x=(x\wedge y)\vee(x\wedge y')$. In an OML this is the symmetric
relation of compatibility, also called commutation.

\begin{mainthm}[Boolean subalgebras]\label{thm:C}
There is a single term $t(u,v,\rho;z)$ in which $z$ occurs twice,
both times positively, with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item In every OML and at every fixed triple, the map $z\maps t(z)$
is monotone, $t(0)=0$ and $t(z)\co t(r)$ for all $z,r$.
\item At the free generators of $\FM(3)$ one has $t(1)\ne0$.
An evaluation in a 216-element OML witnesses this inequality.
\item Given an injection $\{0,1,2\}\sqcup J\emb I$, denote the
corresponding distinct free generators of $\FM(I)$ by
$u,v,\rho$ and $z_j$ for $j\in J$. The elements
$t(u,v,\rho;z_j)$ freely generate a Boolean subalgebra on $J$.
\end{enumerate}
Consequently, if $I$ is infinite, $\FM(I)$ contains a free Boolean
subalgebra on $I$. It contains an uncountable Boolean subalgebra
if and only if $I$ is uncountable.
\end{mainthm}

The final assertion is proved first, in \sect{sec:first},
with an unspecified term in more fixed letters and without a computer.
Only the assertion that three fixed letters and the displayed formula
suffice uses the 216-element table.

Two further consequences of \thm{thm:A} are worth noting. By
Corollary~\ref{cor:word} the word problem of every finitely presented
OML reduces to that of $\FM(3)$. By \prop{prop:nonproj} the
16-element algebra $\MO_3\times\two$ embeds in $\FM(3)$ but is not
projective. This contrasts with \thm{thm:ol}, by which a finite OL
embeds in a free OL exactly when it is projective.

\subsection{Background and proof strategy}
Three rank results are collected in \cite[Theorem~4.5]{HW}.
Bruns \cite[(3.4)]{B} embedded the countably generated free OL in
$\FO(2)$. For OMLs the corresponding result at rank three is due to
Harding \cite[Theorem~6.3]{H}. The two-generated free OML is
$\two^4\times\MO_2$. See \cite{Ber}, \cite[(1.2)]{BK} and \cite{Kal}.
These results supply the rank reductions and the ambient algebra at
rank two. The classification still requires determining which
subalgebras actually occur.

For ordinary lattices, Nation's theorem \cite[Theorems~1.4 and~4.7]{N}
characterizes finite sublattices of free lattices by
$(\sdm),(\sdj)$ and~\eqref{eq:W}. Two difficulties arise in passing to
OLs. In Bruns's construction of a free OL, different lattice words
collapse to the same bound. Conversely, an ordinary lattice embedding
provides no control over the prescribed orthocomplement. In
Sections~\ref{sec:words} and~\ref{sec:section} we treat the collapse
at zero by a descent on words and construct a section in the OL
signature. This gives a second, purely finite criterion independent
of Nation's theorem. The complement counterexample in
\sect{sec:complements} uses two free generators and a ten-element OL.

For OMLs the reduction of the finite problem to rank three and
the necessary condition of a homomorphism to $\two$ are recorded
in \cite[Propositions~6.1 and 6.2]{Survey}. The finite factorization
and the rank-two non-Boolean product examples occur in
\cite[\S6.3]{Survey}. We prove sufficiency for finitely presented
OMLs at rank at least three, answering in particular
\cite[Problem~6.3]{Survey}. We solve a finite system of equations
inside a free OML while retaining every distinction between term
values in a specified solution. The same projection calculation
also produces the term in \thm{thm:C}. Two successive projections
interchange two values. Their join therefore commutes with each
of a prescribed family of coefficients. For \thm{thm:A} we use that
join to impose equations in an interval. For \thm{thm:C} we intersect
it with a term measuring the failure of an orthoarguesian identity.
The resulting values commute with one another.

\paragraph{Relation to the word problem.}
Problem~3 of \cite{HW} asks for a decision procedure for identities
of OMLs. It was answered negatively in \cite{Word}, for sixty variables
and then for three \cite[Corollary~11.3]{Word}. The proof translates
the words of a group presentation into identities. It makes the finitely
many inequalities needed for one particular rewriting argument hold
identically, and it detects failures in height four. The present
\thm{thm:diagram} has a different input and a different conclusion.
It takes an arbitrary finite system of equations together with an
arbitrary solution, and it returns a solution in a free OML that keeps
every distinction of the given one. It therefore gives embeddings,
rather than only reductions between identities. Conversely, a single finitely presented
OML with an undecidable word problem, such as the one in \cite{OneRel},
now gives another proof that the word problem of $\FM(3)$ is undecidable.
The two papers share the identity in \lem{lem:input}, which is proved
again here, and two factors of a transition term, identified
after~\eqref{eq:Q}. The results of \cite{Word} are not used in any proof.

\paragraph{Moving terms.}
The number of blocks and the size of an individual block are different
questions. Matou\v{s}ek \cite[Theorem~2.7, pp.~258--259]{M} proves that already at
countably infinite rank there are uncountably many blocks. At that
rank each block is countable. The moving-polynomial criterion
\cite[\S7.1, Theorem~7.1]{Survey} asks for a term $s$ with a finite
parameter tuple $\bar a$ satisfying
\begin{equation}\label{eq:criterion}
 \mathrm{OML}\models s(\bar a;x)\co s(\bar a;y),\qquad
 \mathrm{OML}\not\models s(\bar a;x)=s(\bar a;y).
\end{equation}
Existence is equivalent to an uncountable Boolean subalgebra in
some free OML. The sharper reduction to at most three parameters
and its equivalence to a free Boolean subalgebra of full infinite
rank appear in \cite[Theorem~2.1]{Mov}, where the existence of such a
term is left open. Sections~\ref{sec:cycle}--\ref{sec:boolean} construct
one and prove the free Boolean conclusion directly.
\sect{sec:om} completes the OML classification.

\section{One complement pair for both failures}\label{sec:complements}
In either variety the free algebra of rank zero is $\two$. In rank
one the bounds, the generator and its orthocomplement form a
subalgebra. They are distinct, as is seen by assigning the generator
to an atom of $\two^2$. Thus the free algebra is $\two^2$. This
proves the first two rows of \thm{thm:A}. At every rank, an
assignment to $\two$ distinguishes the bounds, excluding the
one-element algebra as a bounded subalgebra.

\begin{proof}[Proof of \thm{thm:B}]
As observed in \cite[\S6.4]{Survey}, when $b$ is a lattice complement
of $a$, the equalities $a\vee(a'\vee b)=1$ and $a\wedge(a'\wedge b)=0$
are automatic. We test the other two equalities.
In a Boolean algebra the unique lattice complement of $a$ is $a'$,
so the preceding observation settles ranks zero and one.
For distinct free generators $x,y$ put
\[
 m=x\wedge y,\quad u=x\wedge(x'\vee m),\quad
 v=y\wedge(y'\vee u),\qquad a=v',\quad b=u.
\]
In any OL we have $m\le u\le x$ and $m\le v\le y$. Therefore
\begin{align*}
 a\wedge b &=v'\wedge u\le m'\wedge u
          =(x\wedge m')\wedge(x'\vee m)=0,\\
 (a\vee b)'&=v\wedge u'=(y\wedge u')\wedge(y'\vee u)=0 .
\end{align*}
These are identities, so $a,b$ are complements in the free OL.

For the two failures, start with the Boolean algebra on atoms
$r,d,c$ and write $Y=c'=r\vee d$. Add a coatom $X$ and its mate
$X'$, an atom. The following table gives \emph{all} strict
comparisons among proper elements.
\begin{center}
\begin{tabular}{@{}lcccc@{}}
\toprule
Coatom & $X$ & $Y$ & $r'$ & $d'$\\
Atoms below it & $r$ & $r,d$ & $d,X',c$ & $r,c$\\
\bottomrule
\end{tabular}
\end{center}
Any two distinct coatoms have at most one common atom below them,
and dually for two atoms. Hence all meets and joins exist. The
pairing reverses the order and pairs incomparable proper points, so
with $0'=1$ this is an OL.

Evaluate $x=X$ and $y=Y$. Then $m=r$, $X'\vee r=1$ and
$c\vee X=1$, whence $u=X$, $v=Y$, $a=c$ and $b=X$. We obtain
\[
 a\wedge(a'\vee b)=c\ne0,\qquad
 a\vee(a'\wedge b)=c\vee r=d'<1.
\]
Any extension of this assignment to the other generators induces a
homomorphism out of the free OL. It separates both proposed identities,
so the same pair fails both tests in the free OL.
\end{proof}

The ten-element OL is an evaluation target. The argument does not
require it to embed in the free algebra.

\section{Necessary conditions in a free ortholattice}\label{sec:words}
We now prove the OL column of \thm{thm:A}. The proof will also
characterize the finite projective OLs, where projectivity throughout
means lifting along surjective homomorphisms. This is called weak
projectivity in \cite[\S9]{BH}.

\subsection{What survives signed reduction}
Let $\eta:K\emb\FO(I)$ be an OL embedding, with $K$ finite and
$\abs K>2$. Write $K^\circ=K\setminus\{0,1\}$. Let
$\FW=\FL(I\sqcup I')$ be the ordinary free lattice on two disjoint
copies of $I$. Interchanging paired letters and interchanging meet
and join defines a dual involution on $\FW$. The map
\[
                 \alpha:\FW\longrightarrow\FO(I)
\]
sends a signed letter to the corresponding generator or its
orthocomplement. It preserves the lattice operations and the
involution.

We recall exactly what is used from Bruns's construction
\cite[\S1, pp.~978--980, (1.1)--(1.3)]{B}. For $p\in K^\circ$ take a
reduced signed word $\wo{p}$ representing $\eta(p)$. Equalities and
comparisons between the $\wo{p}$ below are in $\FW$. We have
\[
 \wo{p}\le \wo{q}\ \Longleftrightarrow\ p\le q,\qquad
 \wo{p'}=\wo{p}',\qquad \alpha(\wo{p})=\eta(p).
\]
Meets and joins of proper operands with proper result are preserved.
If $a,b\in K^\circ$ and $a\vee b=1$, the ordinary join of their reduced
words fails the reduction test. The test gives
\begin{equation}\label{eq:collapse}
          \wo{a'}\le \wo{a}\vee \wo{b}
             \quad\text{or}\quad \wo{b'}\le \wo{a}\vee \wo{b}.
\end{equation}
In particular, two joins evaluating to $1$ in the OL need not be
equal in $\FW$. The dual warning applies at $0$.

We use the following consequences of Whitman's word test for
ordinary free lattices \cite[Corollary~1.5, Theorem~1.8 and
Corollary~1.9]{FJN}. Letters are join prime and meet prime, and
\eqref{eq:W} holds. Here a join-prime element $p$ satisfies
$p\le y\vee z\Rightarrow p\le y$ or $p\le z$.
For clarity, these facts also yield semidistributivity. Suppose
$x\wedge y=x\wedge z=u$ in $\FW$. For any word $v$ with $u\le v$
we prove $x\wedge(y\vee z)\le v$ by induction on $v$. A meet on
the right reduces to both factors. For a join, use induction if
$u$ lies below either factor. Otherwise apply \eqref{eq:W} to
each of the two expressions for $u$. Either $x\le v$ or both
$y,z\le v$. For a letter the same alternative follows by meet
primality. Taking $v$ to represent $u$ gives $(\sdm)$.
Duality gives $(\sdj)$.

\begin{lemma}\label{lem:partial}
The lattice $K$ satisfies \eqref{eq:W} and satisfies $(\sdm)$ whenever
the common meet is nonzero.
\end{lemma}
\begin{proof}
A failure of \eqref{eq:W} would have proper arguments, nonzero meet
and nontop join. It would therefore lift to a failure in $\FW$.
This also recovers the assertion of \cite[Proposition~6.10(3)]{BH}.
Suppose $x\wedge y=x\wedge z=d>0$. An argument equal to $1$ gives
the result immediately. Otherwise the two lifted meets both equal
$\wo{d}$. Apply $(\sdm)$ in $\FW$ and then apply $\alpha$. This works
even when $y\vee z=1$.
\end{proof}

\subsection{A word length that detects proper joins}
The two ordinary meets in the preceding proof may differ if $d=0$.
To handle that case, assign to every nonempty syntactic word $v$ the
element
\[
        \ceil{v}=\bigwedge\{s\in K:\alpha(v)\le \eta(s)\}.
\]
The indexing set contains $1$. Finiteness and meet preservation give
\[
        \ceil{v}\le s\quad\Longleftrightarrow\quad\alpha(v)\le \eta(s).
\]
It follows that $\ceil{\wo{p}}=p$ and that $v\le u\vee w$ in $\FW$ implies
$\ceil{v}\le \ceil{u}\vee \ceil{w}$ in $K$. The words need not be reduced.
Let $\ell(v)$ count their leaves, with multiplicity. For $p\in K^\circ$ set
\begin{equation}\label{eq:length}
       \lambda(p)=\min\{\ell(v):v\le \wo{p}\text{ in }\FW,\ \ceil{v}=p\}.
\end{equation}
The word $\wo{p}$ is a candidate.

\begin{lemma}[Splitting a short word]\label{lem:split}
Let $p,a,b\in K^\circ$ with $\wo{p}\le \wo{a}\vee \wo{b}$, $p\nleq a$ and
$p\nleq b$. There are nonempty words $u_a,u_b$ such that
\[
\begin{gathered}
 u_a\le \wo{a},\qquad u_b\le \wo{b},\qquad
 \ell(u_a)+\ell(u_b)\le\lambda(p),\\
 d_a=\ceil{u_a}\le a,\qquad d_b=\ceil{u_b}\le b,\qquad p\le d_a\vee d_b.
\end{gathered}
\]
In particular, $d_i=i$ for either $i\in\{a,b\}$ implies
$\lambda(i)<\lambda(p)$.
\end{lemma}
\begin{proof}
Choose a minimizing $v$ in \eqref{eq:length}. Starting at its root,
inspect subwords known to be below $\wo{a}\vee \wo{b}$. If the current
subword is below $\wo{a}$ or $\wo{b}$, assign it to one such side and stop
on that branch. Otherwise a letter is impossible by join primality.
For a join, continue with both children. For a meet,
\eqref{eq:W} gives one child below $\wo{a}\vee \wo{b}$, and we continue
with that child alone.

The selected subtrees are disjoint and their join dominates $v$.
If they had all been assigned to one side, we would have $v\le \wo{a}$
or $v\le \wo{b}$, which would give $p\le a$ or $p\le b$. Joining the
subwords on each side now gives $u_a,u_b$. The new join symbols add
no leaves. Taking ceilings proves the remaining inequalities, and
each word uses strictly fewer leaves than $v$.
\end{proof}

We shall use the same lemma when given an ordinary lattice embedding
$h:K\emb\FL(X)$ in an ordinary free lattice. In that case take
$\wo{p}=h(p)$, choosing word representatives, and use
$\ceil{v}=\bigwedge\{s:v\le h(s)\}$. This is needed only for words
below $h(1)$, which include every selected subword and each of the
two joins $u_a,u_b$. No property of $h(p')$ is required.

\subsection{The case of a zero meet}
An atom $p$ of an OL is join prime precisely when for every $y$
one has $p\le y$ or $p\le y'$. Necessity follows from $y\vee y'=1$.
For sufficiency, any two elements failing to dominate $p$ are then
both below $p'$, and their join cannot dominate $p$.

\begin{proposition}\label{prop:prime}
Every atom of $K$ is join prime.
\end{proposition}
\begin{proof}
Suppose otherwise and choose a nonprime atom $p$ with $\lambda(p)$
least among the nonprime atoms. The set
\[
                \mathcal N=\{y\in K:p\nleq y,\ p\nleq y'\}
\]
is nonempty, contained in $K^\circ$ and closed under complementation.
We first prove that every minimal $y$ in $\mathcal N$ satisfies
\begin{equation}\label{eq:bad}
                     \wo{y'}\le \wo{p'}\vee \wo{y} .
\end{equation}
The coatom $p'$ does not dominate $y$, so $p'\vee y=1$.
If \eqref{eq:bad} fails, \eqref{eq:collapse} forces
$\wo{p}\le \wo{p'}\vee \wo{y}$. Apply \lem{lem:split} to this inequality.
Every $i<y$ is below $p'$, since $p\nleq i$ and $i\notin\mathcal N$.
It follows that the ceiling assigned to $y$ must be $y$ itself,
or both ceilings would be below $p'$. Hence $\lambda(y)<\lambda(p)$.
If $y$ were an atom, $y\nleq p,p'$ would make it another nonprime
atom, contrary to minimality.

Thus $d=y\wedge p'$ is positive and is the greatest strict lower
element of $y$. First suppose $p\vee d<1$. Then $y\le p\vee d$.
Indeed, if this failed, $y\wedge(p\vee d)=d=y\wedge p'$.
By \lem{lem:partial}, joining $p\vee d$ with $p'$ would give $y=d$.
Since $p\vee d$ is proper, we get $\wo{y}\le \wo{p}\vee \wo{d}$.
Here $y\nleq p,d$. In \lem{lem:split} the ceiling on the side of
the atom $p$ must be $p$, since a zero ceiling would give $y\le d$.
This yields $\lambda(p)<\lambda(y)$, a contradiction.

It remains that $p\vee d=1$. If $\wo{d'}\le \wo{p}\vee \wo{d}$, then
\[
       \wo{y'}\le \wo{d'}\le \wo{p}\vee \wo{d}\le \wo{p'}\vee \wo{y} ,
\]
where we used $\wo{p}\le \wo{p'}\vee \wo{y}$ and $d\le y$.
This contradicts our assumption. Thus \eqref{eq:collapse} gives
$\wo{p'}\le \wo{p}\vee \wo{d}$. It follows that
$\wo{p'}\vee \wo{y}=\wo{p}\vee \wo{y}$. Apply $(\sdj)$ in $\FW$ and then
$\alpha$ to obtain $1=(p'\wedge p)\vee y=y$, again impossible.
This proves \eqref{eq:bad}.

Finally, choose $y$ minimal in $\mathcal N$ and $z$ minimal in $\mathcal N$ below
$y'$. Such a $z$ exists and is itself minimal in $\mathcal N$. Since
$z\le y'$ and $y\le z'$, the two instances of \eqref{eq:bad} give
$\wo{p'}\vee \wo{y}=\wo{p'}\vee \wo{z}$. Applying $(\sdj)$ in $\FW$ and
then $\alpha$ gives $1=p'\vee(y\wedge z)=p'$, a contradiction.
\end{proof}

If $x\wedge y=x\wedge z=0$, an atom below $x\wedge(y\vee z)$
would now be below $y$ or $z$, which is impossible. Every nonzero
element has an atom below it by finiteness. This proves the missing
case of $(\sdm)$. The involution gives $(\sdj)$, proving $K\in\mathcal S$.

\section{Constructing an ortholattice section}\label{sec:section}
We next convert information about the lattice reduct into an embedding
preserving the chosen involution. We first state the finite
condition that governs the order in which joins are imposed.

\subsection{A directed graph on proper elements}
Let $K$ be any finite nontrivial OL and $K^\circ=K\setminus\{0,1\}$.
For $p\in K^\circ$, consider the ordered pairs $(a,b)$ satisfying
\begin{equation}\label{eq:cover}
             p\le a\vee b<1,\qquad p\nleq a,\qquad p\nleq b.
\end{equation}
Here $a,b$ are automatically incomparable and proper. For every
coordinatewise minimal such pair draw arrows $p\to a$ and $p\to b$.
Denote this graph by $\mathcal G_K$. Acyclicity is equivalent to the
existence of a function $\rk:K^\circ\to\nn$ satisfying
\begin{equation*}\tag{R}\label{eq:rank}
\begin{split}
 \text{if \eqref{eq:cover} holds, there exist }c\le a,\ d\le b
 \text{ with }\\
        p\le c\vee d\quad\text{and}\quad
        \max\{\rk(c),\rk(d)\}<\rk(p).
\end{split}
\end{equation*}
Indeed a minimal pair must use itself in \eqref{eq:rank}. Conversely
minimize a pair below $(a,b)$ and use the longest directed path length
from each vertex. For $K^\circ\ne\varnothing$ these lengths are at most
$\abs{K^\circ}-1$.

The graph is a relative of the dependency relation used in the study of
finite sublattices of free lattices \cite{JN}, \cite[Chapter~II]{FJN}, where
acyclicity plays the same role. That relation connects join irreducible
elements through minimal join covers of arbitrary finite length. Here
the vertices are all proper elements and the covers have two members.
Covers with join~$1$ are excluded because, by~\eqref{eq:collapse}, a
join equal to $1$ in a free OL need not dominate the corresponding
words in the free lattice.

\begin{lemma}\label{lem:rank}
The graph $\mathcal G_K$ is acyclic if $K$ embeds as an OL in a
free OL, or if its ordinary lattice reduct embeds in a free lattice.
\end{lemma}
\begin{proof}
For a minimal pair $(a,b)$ in \eqref{eq:cover}, we have
$\wo{p}\le \wo{a}\vee \wo{b}$ in either interpretation of \lem{lem:split}.
In the OL case this uses $a\vee b<1$. The ceilings $d_a,d_b$ in
that lemma again satisfy \eqref{eq:cover} in place of $a,b$.
Minimality gives $d_a=a$ and $d_b=b$. Thus both arrows strictly
decrease $\lambda$.
\end{proof}

\begin{theorem}\label{thm:ol}
For a finite nontrivial OL $K$, the following are equivalent.
\begin{enumerate}[label=\textup{(\arabic*)}]
 \item $K$ embeds as an OL in some free OL.
 \item $K\in\mathcal S$.
 \item Its ordinary lattice reduct embeds in an ordinary free lattice.
 \item $K$ satisfies \eqref{eq:W}, all its atoms are join prime,
 and $\mathcal G_K$ is acyclic.
 \item $K$ is a retract of $\FO((\abs K-2)/2)$.
 \item $K$ is projective with respect to surjective OL homomorphisms.
 \item $K$ embeds as an OL in $\FO(2)$.
\end{enumerate}
\end{theorem}

The algebra $\two$ satisfies every condition, so assume $\abs K>2$.
We proved (1)$\Rightarrow$(2) in \sect{sec:words}. The equivalence
of (2) and (3) is Nation's theorem \cite[Theorem~4.7]{N}, also
\cite[Theorem~5.55]{FJN}. For (3)$\Rightarrow$(4), use
\lem{lem:rank} and the laws in (2). Indeed, if an atom $p$ lies
below neither $x$ nor $y$, then $p\wedge x=p\wedge y=0$, so
$(\sdm)$ gives $p\wedge(x\vee y)=0$. There is also a direct proof
of (1)$\Rightarrow$(4), by \lem{lem:partial}, \prop{prop:prime}
and \lem{lem:rank}. It avoids the ordinary lattice characterization.

\subsection{An order-preserving choice of lifts}
Assume (4). Choose one representative $p$ of each orthocomplementary
pair in $K^\circ$. Write $F_0$ for the free OL with one generator $g_p$ per
representative and $\ev:F_0\to K$ for evaluation at them.
This map is onto. First construct an isotone family $(x_i)_{i\in K^\circ}$
in $F_0$ such that
\begin{equation}\label{eq:lifts}
              x_{i'}=x_i',\qquad\ev(x_i)=i .
\end{equation}
Insert pairs one at a time. If $\mathcal T$ consists of the points already
treated, put
\[
  l=\bigvee_{\substack{i\in\mathcal T\\i\le p}}x_i,\qquad
  h=\bigwedge_{\substack{i\in\mathcal T\\p\le i}}x_i,\qquad
  x_p=(g_p\vee l)\wedge h,\qquad x_{p'}=x_p'.
\]
An empty join is $0$ and an empty meet is $1$. Isotonicity gives
$l\le h$, and $\ev(l)\le p\le\ev(h)$. All comparisons
involving $p'$ follow by duality since $\mathcal T$ is closed under the
involution. The two proper elements $p,p'$ are incomparable.

For $z\in K^\circ$ and $R\in F_0$ make the simultaneous change
\begin{equation}\label{eq:change}
 x_i^+=
 \begin{cases}
    x_i\vee R'& z\le i,\\
    x_i\wedge R& i\le z',\\
    x_i&\text{otherwise}.
 \end{cases}
\end{equation}
The first region is an up-set and the second a disjoint down-set.
This proves isotonicity of the new family, by considering a comparison
within one region or between regions. The two regions are interchanged
by the involution. If $z'\le\ev(R)$, evaluation on the
second region is unchanged, and the same follows on the first
by duality. Thus \eqref{eq:lifts} persists.

\subsection{Imposing all the joins}
Let $\At$ be the set of atoms of $K$. We have $\bigvee\At=1$,
since otherwise an atom below $(\bigvee\At)'$ would also be below
$\bigvee\At$. Choose $z\in\At$ and apply \eqref{eq:change} with
$R=\bigvee_{d\in\At}x_d$. We have $\ev(R)=1$.
No atom value decreases, and the new value at $z$ dominates $R'$.
The atom values now join to $1$. As all atoms are join prime, this
also forces $x_i\vee x_j=1$ whenever $i,j\in K^\circ$ and $i\vee j=1$.

Fix $\rk$ as in \eqref{eq:rank}. It remains to treat the unordered
pairs $A=\{a,b\}$ of incomparable proper elements with
$j_A=a\vee b<1$. Process them in nondecreasing order of
$k(A)=\max\{\rk(a),\rk(b)\}$, breaking ties arbitrarily.
At the step for $A$ put
\[
           R=x_a\vee x_b,\qquad z=j_A'.
\]
In particular $\ev(R)=j_A=z'$. Apply \eqref{eq:change}.

\begin{lemma}\label{lem:preserve}
This step imposes $x_{j_A}^+=x_a^+\vee x_b^+$, preserves all
previously imposed joins and keeps the join of the atom values
equal to $1$.
\end{lemma}
\begin{proof}
Suppose the invariants hold before the step. We first show
\begin{equation}\label{eq:protect}
          i\le j_A,\quad \rk(i)\le k(A)\quad\Longrightarrow\quad x_i\le R
          \qquad(i\in K^\circ).
\end{equation}
This is isotonicity if $i\le a$ or $i\le b$. Otherwise use
\eqref{eq:rank} to get $c\le a,d\le b$ with $i\le c\vee d$ and
$\max\{\rk(c),\rk(d)\}<\rk(i)\le k(A)$. The pair $\{c,d\}$ is incomparable,
has proper join, and was processed strictly earlier. Thus
$x_i\le x_{c\vee d}=x_c\vee x_d\le R$.

By \eqref{eq:protect}, no operand of an earlier pair or of $A$
decreases. No atom value decreases either, since each atom under
$j_A$ lies below $a$ or $b$. The new value at $j_A$ is
$x_{j_A}\wedge R=R$, by old isotonicity. It dominates the new
operand values by new isotonicity, and their join dominates $R$.

For an earlier pair $B$, only an increase of $x_{j_B}$ could
jeopardize its equation. In that case
\[
                     \bigwedge_{a_0\in A}a_0'=j_A'\le j_B
                          =\bigvee_{b_0\in B}b_0 .
\]
By \eqref{eq:W}, either $a_0'\le j_B$ for some $a_0\in A$, or
$j_A'\le b_0$ for some $b_0\in B$. In the first case
\[
 R'\le x_{a_0'}\le x_{j_B}
       =\bigvee_{i\in B}x_i\le\bigvee_{i\in B}x_i^+ .
\]
In the second, $x_{b_0}^+$ dominates $R'$ by construction.
In both cases the new join of the operands dominates
$x_{j_B}\vee R'=x_{j_B}^+$. Isotonicity gives the reverse inequality.
\end{proof}

\begin{proof}[Completion of \thm{thm:ol}]
Set $x_0=0,x_1=1$. All joins are now preserved, including comparable
pairs and joins equal to $1$. The involution gives meet preservation.
By \eqref{eq:lifts} the map $i\maps x_i$ is a section of
$\ev$, proving (4)$\Rightarrow$(5).

A retract of a free algebra is projective for surjections. Indeed,
given $h:K\to N$ and a surjection $M\to N$, lift $h\ev$
on the free generators and compose the resulting map with the section.
Conversely projectivity lifts the identity through $\ev$.
This proves (5)$\Leftrightarrow$(6). For (5)$\Rightarrow$(7) use
Bruns's embedding $\FO(\nn)\emb\FO(2)$ \cite[(3.4)]{B}. The free
algebra on a subset embeds in the free algebra on the whole set,
since the map on generators has a left inverse after sending unused
generators to zero. Finally (7) implies (1). This also proves the OL
column of \thm{thm:A} for every rank at least two.
\end{proof}

Condition (4) gives a direct test, while (2) takes only
$O(\abs K^4)$ table lookups. For example, among finite Boolean
algebras the nontrivial ones with at most three atoms occur,
in agreement with \cite[Proposition~9.14]{BH}. Indeed, a failure
of \eqref{eq:W} requires two distinct atoms under the meet, one
missing from each joinand, and two further distinct atoms outside
the join, one in each meet factor. Conversely, for at least four
atoms partition them into four nonempty groups with joins
$u_1,\ldots,u_4$. Then $u_3'\wedge u_4'=u_1\vee u_2$ violates
\eqref{eq:W}.

The acyclicity requirement in~(4) cannot be omitted.

\begin{proposition}\label{prop:twelve}
There is a 12-element OL that satisfies \eqref{eq:W} and has only join
prime atoms, but whose graph $\mathcal G_K$ has a directed cycle. No OL
with fewer elements has these properties.
\end{proposition}
\begin{proof}
Take a five-element lattice with bounds $a<c$ and three pairwise
incomparable elements $b_1,b_2,b_3$ between them. Take a disjoint copy of its
dual, writing $x'$ for the copy of $x$, and add new bounds $0,1$.
Elements of different copies have meet $0$ and join $1$. The result
is an OL with atoms $a,c'$.

The elements not above $a$ are $0$ and those of the second copy, and
they are closed under joins. Hence $a$ is join prime, and so is $c'$
by symmetry. In a failure of \eqref{eq:W} the meet is nonzero and the join is
not~$1$, so all four arguments lie in one copy. The two arguments of the
meet are incomparable. Their meet is therefore the least element of that
copy, which lies below every element of it. This is a contradiction.
Finally $b_1\le b_2\vee b_3=c<1$ is a minimal instance of~\eqref{eq:cover},
and the same holds after permuting the indices. Thus
$b_1\to b_2\to b_1$ is a cycle.

An enumeration of all OLs with at most ten elements shows that
\eqref{eq:W} and the primality of the atoms imply acyclicity there. An OL
has an even number of elements unless it is trivial.
\end{proof}

\section{Projections with a common input}\label{sec:cycle}
We turn to OMLs. In this section we give a term that commutes with
several specified elements. The input to the term can vary within
a principal ideal. For the Boolean construction we shall let it vary.
For the embedding of a finite presentation we shall reduce it once
more to enforce the relations.

\subsection{Projection calculus}
Write $x\perp y$ for $x\le y'$. For $a$ in an OML $L$ let
\[
 \pi_a x=a\wedge(a'\vee x),\qquad G_a y=a'\vee(a\wedge y).
\]
The map $\pi_a$ is the Sasaki projection \cite{Sas}, and $G_a$ is its
right adjoint. We read compositions from right to left. The interval $[0,a]$
is an OML with top $a$ and complement $z\maps a\wedge z'$.
Indeed the dual orthomodular law gives
$a\wedge(a'\vee z)=z$ for $z\le a$, which proves involutivity,
and the remaining axioms follow by restriction and orthomodularity.
In particular, for $u\le a$ and $v\le a'$,
\begin{equation}\label{eq:orthparts}
                  a\wedge(u\vee v)=u
\end{equation}
by meeting first with $v'\ge a$.

The next lemma collects standard facts on Sasaki projections and commuting
elements. The statements on commutants belong to the circle of the
Foulis--Holland theorem \cite{Fou,Hol}. See \cite{Kal,Ber} for textbook
accounts. We include a short proof because the formulas are used
throughout.

\begin{lemma}\label{lem:proj}
The Sasaki projection $\pi_a$ preserves finite joins and satisfies
\begin{equation}\label{eq:adj}
 \pi_a x\le y\ \Longleftrightarrow\ x\le G_a y,\qquad
 \pi_a x\perp y\ \Longleftrightarrow\ x\perp\pi_a y .
\end{equation}
If $b\le a$ then $\pi_b\pi_a=\pi_b$.
Moreover $x\co a$ is equivalent to $\pi_a x\le x$, and in this case
$\pi_a x=a\wedge x$. Compatibility is symmetric. The set
$\Com(a)=\{x:x\co a\}$ is a subalgebra and
\begin{equation}\label{eq:cut}
 \Com(a)\longrightarrow [0,a]\times[0,a'],\qquad
 x\longmapsto(a\wedge x,a'\wedge x)
\end{equation}
is an isomorphism with inverse $(u,v)\maps u\vee v$.
If $a\co b$ then $\pi_a\pi_b=\pi_{a\wedge b}$.
\end{lemma}
\begin{proof}
Orthomodularity gives $a'\vee\pi_a x=a'\vee x$, and its dual gives
$\pi_a G_a y=a\wedge y$. These formulas and monotonicity give
the adjunction. Hence $\pi_a$ preserves finite joins, including $0$,
and $G_a(y')=(\pi_a y)'$ gives the orthogonality equivalence.
When $b\le a$, joining the first formula with $b'$ gives nesting.

If $x\co a$, project its splitting onto $a$ to get $\pi_a x=a\wedge x$.
Conversely, suppose $\pi_a x\le x$. As $x\le a'\vee\pi_a x$, we have
$x\wedge(\pi_a x)'\le a'$ by \eqref{eq:orthparts}. Orthomodularity
splits $x$ at $\pi_a x$, giving $x\co a$.
For symmetry, write $x=u\vee v$ with $u=a\wedge x$, $v=a'\wedge x$.
Since $a\le v'$, we have $a\wedge u'=a\wedge x'$. Splitting $a$
at $u$ gives $a\co x$.

The definition and symmetry give closure of $\Com(a)$ under
complement. The projection criterion gives closure under joins,
and duality supplies meets. In \eqref{eq:cut} both coordinates
preserve meets and, by the projection formula on $\Com(a)$, joins.
They preserve relative complements since $a\wedge x'=a\wedge u'$
and dually for $a'$. The splitting formula and \eqref{eq:orthparts}
give the two inverse identities.
Finally $\pi_a\pi_b x\le\pi_a b=a\wedge b$ when $a\co b$. Project
this value onto $a\wedge b$ and apply nesting twice.
\end{proof}

\begin{lemma}[Common input, {\cite[Lemma~3.1]{Word}}]\label{lem:input}
If $v=\pi_{h'}x$, then
\[
            x\vee v=\pi_h x\vee v,\qquad
            v\le k'\ \Longrightarrow\ \pi_k\pi_h x=\pi_k x.
\]
\end{lemma}
\begin{proof}
We have $x\le h\vee v$. Write $x\vee v=v\vee t$ with
$t=(x\vee v)\wedge v'$. Then $t\le h$ by \eqref{eq:orthparts}.
Projecting onto $h$ gives $t=\pi_h x$. Projecting the resulting
equality onto $k$ kills $v$ when $v\le k'$.
\end{proof}

\subsection{Several projection cycles}\label{sec:several}
Let $\Lambda$ be a finite set. Take $w,X_0,X_1\le D$ and for each
$\alpha\in\Lambda$ take $P_\alpha,F_\alpha,Z_\alpha,Y_{\alpha0},Y_{\alpha1}$
subject only to
\[
      Z_\alpha\le w\vee D',\qquad Y_{\alpha i}\le P_\alpha
      \quad (i=0,1).
\]
Whenever these entries are to be terms in unrestricted variables, use
$D\wedge\widehat w$, $D\wedge\widehat X_i$ for $w,X_i$ and then
$(w\vee D')\wedge\widehat Z_\alpha$, $P_\alpha\wedge\widehat Y_{\alpha i}$
for $Z_\alpha,Y_{\alpha i}$. This preserves any assignment already
satisfying the bounds.

Define
\begin{align}
 A(h,k;P)&=G_h(G_P k)\wedge G_{h'}k',\label{eq:edge}\\
 C_\alpha&=\bigwedge_{i=0,1}
   \bigl(A(X_i,Y_{\alpha i};P_\alpha)\wedge
           A(Y_{\alpha i},X_{1-i};D)\bigr),\label{eq:cycle}\\
 B_\alpha&=G_{F_\alpha'}w'\wedge G_{F_\alpha}G_{Z_\alpha'}w'
             \wedge G_{F_\alpha}G_{Z_\alpha}C_\alpha,\qquad
 B=\bigwedge_{\alpha\in\Lambda} B_\alpha,\label{eq:B}\\
 s_i(\beta)&=\pi_{X_i}\pi_w\beta,\qquad
 Q(\beta)=s_0(\beta)\vee s_1(\beta).\label{eq:Q}
\end{align}
An empty meet is $1$. The two factors of \eqref{eq:edge} are
the last two factors of the transition term in
\cite[\S4.2, proof of Lemma~4.1]{Word}. Here we arrange the
transitions in cycles that interchange two projected values.
The point of the intermediate input
$\pi_{Z_\alpha}\pi_{F_\alpha}\beta$ is that we can change it with
$\alpha$ while keeping its projection onto $D$ fixed.

\begin{lemma}\label{lem:cycle}
If $\beta\le B$, then $Q(\beta)\le D$ and
\[
       Q(\beta)\co(D\wedge P_\alpha)\qquad(\alpha\in\Lambda).
\]
\end{lemma}
\begin{proof}
The bound follows from $X_i\le D$. Fix an index and temporarily
omit it. For $\gamma=\pi_Z\pi_F\beta$, adjunction gives
\[
 \pi_{F'}\beta\le w',\qquad \pi_{Z'}\pi_F\beta\le w',\qquad
 \gamma\le C .
\]
Two applications of \lem{lem:input} give
$\pi_w\gamma=\pi_w\pi_F\beta=\pi_w\beta$.
Since $\gamma\le w\vee D'$, we have $\pi_D\gamma\le w$. By nesting,
\[
             \pi_D\gamma=\pi_w\gamma=\pi_w\beta,\qquad
             \pi_{X_i}\gamma=s_i(\beta).
\]
For $k\le P$ and $\gamma\le A(h,k;P)$ we have
$\pi_P\pi_h\gamma\le k$ and $\pi_{h'}\gamma\le k'$. Thus
$\pi_P\pi_h\gamma=\pi_k\pi_h\gamma=\pi_k\gamma$
by nesting and \lem{lem:input}. Apply this calculation to each
of the two factors in \eqref{eq:cycle} for a fixed $i$. We obtain
\[
    \pi_P s_i(\beta)=\pi_{Y_i}\gamma,\qquad
    \pi_D\pi_P s_i(\beta)=s_{1-i}(\beta).
\]
Consequently $q=Q(\beta)$ satisfies $\pi_D\pi_P q=q$.
The join $R=q\vee\pi_P q$ has $\pi_D R=q$ and $\pi_P R=\pi_P q$.
Both are below $R$, so $R$ commutes with $D$ and $P$.
Thus $R$ and $D$ both commute with $D\wedge P$, as does their meet
$D\wedge R=q$.
\end{proof}

\section{Commuting values}\label{sec:term}
\subsection{A cut in a common commutant}
For three elements $e,f,c$ put
\begin{equation}\label{eq:gap}
\begin{gathered}
 x=\pi_{e'}c,\qquad y=\pi_{f'}c,\qquad
 T=(x\vee y)\wedge(e\vee f),\\
                  g=\gp(e,f,c)=\pi_{(y\vee T)'}x .
\end{gathered}
\end{equation}
The identity $x\vee T=y\vee T$ is a form of the three-variable
orthoarguesian law \cite[(III), p.~248]{GG},
\cite[Theorem~4.8, (4.25)]{MP}. By \eqref{eq:adj},
$g=0$ is precisely the inequality $x\le y\vee T$.
We use the failure of this inequality. We do not assume the
orthoarguesian law in an OML.

\begin{lemma}\label{lem:gap}
Suppose that $p$ and $r$ each commute with $e,f,c$. Then
\[
    (g\wedge p)\co(g\wedge r).
\]
Moreover, if $p\wedge r=p\wedge r'=0$, then $p\wedge g=0$.
\end{lemma}
\begin{proof}
The commutants of $p$ and of $r$ contain $x,y,T,g$.
We prove the vanishing assertion first. Assume $p\wedge r=p\wedge r'=0$
and set
\[
 m=(p\wedge e)\vee(p'\wedge f),\qquad
 n=m\vee(r\wedge c),\qquad \zeta=m'\wedge n .
\]
We claim
\begin{equation}\label{eq:threeproj}
            \pi_p\zeta\le x,\qquad \pi_{p'}\zeta\le y,\qquad
            \pi_{r'}\zeta\le T .
\end{equation}
Project $\zeta\le m\vee c$ onto $p$. The result is bounded by $e\vee c$.
Also $\zeta\perp\pi_p e=p\wedge e$, so $\pi_p\zeta\perp e$.
This proves the first bound, and the second follows by interchanging
$p,p'$ and $e,f$. By \lem{lem:input},
$\zeta\le\pi_p\zeta\vee\pi_{p'}\zeta\le x\vee y$. Thus $\pi_{r'}\zeta\le x\vee y$
since $r'$ commutes with $x\vee y$. Projecting $n$ onto $r'$ kills
$r\wedge c$ and leaves $\pi_{r'}m\le\pi_{r'}(e\vee f)\le e\vee f$.
This gives the third bound.

Now $g\perp y,T$. By \eqref{eq:threeproj} and \eqref{eq:adj},
$\zeta$ is orthogonal to $\pi_{p'}g$ and $\pi_{r'}g$.
Their join is $g$, by \eqref{eq:cut} for $g$ and $p'\vee r'=1$.
Consequently $\zeta\le g'$.

The other hypothesis $p\wedge r'=0$ gives $p'\vee r=1$ and hence
$\pi_p r=p$. As $c$ commutes with $r,p$, we have
$\pi_p(r\wedge c)=\pi_p\pi_c r=\pi_c\pi_p r=p\wedge c$.
Since $n=m\vee\zeta$, projection onto $p$ gives
\[
       (p\wedge e)\vee\pi_p\zeta=\pi_p n=p\wedge(e\vee c).
\]
Here $p\wedge x$ lies below the right side and is orthogonal to
$p\wedge e$. Since $\pi_p\zeta\le e'$, meeting with $(p\wedge e)'$
and using \eqref{eq:orthparts} gives
$\pi_p x=p\wedge x\le\pi_p\zeta\le g'$, the last step using $\zeta\le g'$
and $p\co g'$. Hence $p\wedge g=\pi_p g\perp x$.
As $p\wedge g\le(y\vee T)'$, it is fixed by $\pi_{(y\vee T)'}$,
so it is orthogonal to $\pi_{(y\vee T)'}x=g$. Thus $p\wedge g=0$.

For general $p,r$, put
$k=(p\wedge r)\vee(p\wedge r')$ and $d=k'\wedge p$.
The element $d$ commutes with $e,f,c$, and
$d\wedge r=d\wedge r'=0$. Applying the first part to $d,r$
gives $g\wedge d=0$. Cutting $p=k\vee d$ by $g$ in \eqref{eq:cut}
yields
\[
 g\wedge p=(g\wedge p\wedge r)\vee(g\wedge p\wedge r').
\]
The first summand is below $g\wedge r$ and the second below
$(g\wedge r)'$. This is the required compatibility.
\end{proof}

\subsection{A family of terms}
We combine the two constructions. The next statement contains the whole
universal part of the argument for \thm{thm:C}.

\begin{proposition}\label{prop:uniform}
Let $\Lambda=\{\mathrm e,\mathrm f,\mathrm c\}$ and let $D,w,X_i$ and
$P_\alpha,F_\alpha,Z_\alpha,Y_{\alpha i}$ satisfy the bounds of
\sect{sec:several} in an OML. With $B$ and $Q$ as there, put
\[
 g=\gp(D\wedge P_{\mathrm e},\,D\wedge P_{\mathrm f},\,D\wedge P_{\mathrm c}),
 \qquad \tau(z)=g\wedge Q(z\wedge B).
\]
Then $\tau$ is monotone, $\tau(0)=0$, and $\tau(z)\co\tau(r)$ for all
$z,r$. If $Q(\beta)=D$ for some $\beta\le B$, then $\tau(1)=g$.
\end{proposition}
\begin{proof}
Projections are monotone and preserve zero, which gives the first two
assertions. By \lem{lem:cycle} both $Q(z\wedge B)$ and $Q(r\wedge B)$
commute with the three arguments of the gap. \lem{lem:gap} gives the third.

For the last assertion, $D=Q(\beta)\le Q(B)\le D$, so $Q(B)=D$.
It remains to see that $g\le D$. In \eqref{eq:gap} the arguments $e,f,c$
now lie below $D$. Therefore $x,y,T\le D$, and
$g\le(y\vee T)\vee x\le D$.
\end{proof}

\section{Realizing a finite list in an extension}\label{sec:extension}
\prop{prop:uniform} is useful only if $Q$ attains the bound $D$ while the
elements $D\wedge P_\alpha$ take prescribed values. We now realize all of
\eqref{eq:edge}--\eqref{eq:Q} at once with this property, for an
arbitrary finite list of prescribed values. The algebras are given by graphs,
and all calculations in this section can be made by hand.

\subsection{Orthomodular lattices from triangles}\label{sec:triangles}
Consider a finite undirected graph without loops, with vertex set $V$.
For $S\subseteq V$ let $S^*$ be the set of common neighbors of $S$, with
$\varnothing^*=V$. Call $S$ closed if $S^{**}=S$.
Symmetry gives $S\subseteq S^{**}$, hence $S^{***}=S^*$ by
antitonicity. Thus the closed sets are precisely the intersections of
neighborhoods, the empty intersection being~$V$. Ordered by inclusion they
form an OL with
\[
 S\wedge R=S\cap R,\qquad S'=S^*,\qquad S\vee R=(S^*\cap R^*)^*,
\]
since $S\cap S^*=\varnothing$ by absence of loops. Graphs
in this role are called orthogonality spaces \cite{Dac,Jen}. We write $p$ for
the closed set $\{p\}$ when it is closed.

\begin{lemma}\label{lem:blocks}
Suppose that every vertex lies on an edge, every edge lies in a triangle, and no
two distinct vertices have more than one common neighbor. The closed
sets are then $\varnothing$, $V$, the singletons and the neighborhoods
of single vertices. They form an OML with $2\abs V+2$ elements.
Let $p,r$ be distinct and not adjacent. Then $\pi_p r=p$. If $s$ is their
common neighbor and $psq$ is the triangle on the edge $ps$, then
\begin{equation}\label{eq:third}
             p\vee r=s',\qquad \pi_{p'}r=q .
\end{equation}
\end{lemma}
\begin{proof}
Each neighborhood $p^*$ has at least two elements, namely two vertices
of a triangle containing $p$. Two different neighborhoods meet in at
most one vertex. A vertex other than $p$ adjacent to all of $p^*$ would share two
neighbors with $p$, so $p^{**}=\{p\}$. This gives the list of closed sets.
The $2\abs V+2$ sets listed are distinct.

For orthomodularity let $S\subsetneq R$ be closed. The cases
$S=\varnothing$ and $R=V$ are clear. Otherwise $S=\{p\}$ and $R=q^*$ with
$p,q$ adjacent. Let $pqr$ be the triangle on this edge. Then
$S^*\cap R=p^*\cap q^*=\{r\}$ and
$S\vee\{r\}=(\{p,r\}^*)^*=q^*=R$.

Now let $p,r$ be distinct and not adjacent. Then $p'\vee r=(\{p\}\cap r^*)^*=V$ and
$\pi_p r=p$. If $p^*\cap r^*=\{s\}$, then $p\vee r=s^*=s'$ and
$\pi_{p'}r=p^*\cap s^*=\{q\}$.
\end{proof}
A pair of vertices with two common neighbors produces a cycle
of at most four triangles in which consecutive triangles share a vertex.
The hypothesis thus excludes loops of order
three and four, as in Greechie's loop lemma \cite{GrA,Kal} for blocks with
three atoms. We refer to \eqref{eq:third} as passing to the third
vertex.

\begin{lemma}\label{lem:base}
Let $M_0$ be given by the fifteen vertices and eight triangles
\begin{equation}\label{eq:base}
\begin{gathered}
 \bar e\,\bar x\,\bar k,\quad \bar f\,\bar y\,\bar l,\quad
 \bar e\,\bar m\,\bar 1,\quad \bar f\,\bar m\,\bar 2,\\
 \bar x\,\bar n\,\bar 3,\quad \bar y\,\bar n\,\bar g,\quad
 \bar c\,\bar k\,\bar 4,\quad \bar c\,\bar l\,\bar 5 .
\end{gathered}
\end{equation}
It is an OML with $32$ elements, and
$\gp(\bar e,\bar f,\bar c)=\bar g\ne0$.
\end{lemma}
\begin{proof}
Nine vertices lie in two triangles each. They connect the first two
triangles by three disjoint paths, through $\bar e,\bar m,\bar f$, through
$\bar x,\bar n,\bar y$ and through $\bar k,\bar c,\bar l$. Hence every
cycle of triangles has length six, and \lem{lem:blocks} applies.
The common neighbor of $\bar e,\bar c$ is $\bar k$, that of
$\bar f,\bar c$ is $\bar l$. Two uses of \eqref{eq:third} give
$x=\bar x$ and $y=\bar y$ in \eqref{eq:gap}. Next
$\bar x\vee\bar y=\bar n'$ and $\bar e\vee\bar f=\bar m'$, and
$\bar m,\bar n$ have no common neighbor. Thus $T=0$. Finally
$\pi_{\bar y'}\bar x$ is the third vertex of the triangle on
$\bar y\bar n$, which is $\bar g$.
\end{proof}

\subsection{Pasting and splitting}
Let $X,Y$ contain a common bounded sub-OML $S$. Identify their copies
of $S$ in the disjoint union. Keep each original order and declare
$x\le y$, for $x\in X,y\in Y$, when $x\le_X s\le_Y y$ for some
$s\in S$, with the symmetric rule in the other direction. This gives a
partial order. Indeed, a path entering and leaving one side through
$s,t\in S$ can be shortened using $s\le_S t$, since both embeddings
reflect order. Thus paths within a side add no inequalities, and
mutual comparison across sides forces both elements to be the same
member of $S$. Constructions of this kind go back to Greechie \cite{GrS}.
We state the case that is needed.

\begin{lemma}\label{lem:paste}
Suppose that no point of $X\setminus S$ is comparable with a point of
$Y\setminus S$, and that each point has a greatest member of $S$ below
it. Then the union is an OML containing both sides as subalgebras.
The second assumption holds whenever $S$ is finite.
\end{lemma}
\begin{proof}
For two points on one side, a lower bound from the other side reaches
them through $s,t\in S$, hence reaches their meet through $s\wedge t$.
The original meet is therefore preserved. For two points outside $S$
on opposite sides, every lower bound lies in $S$. Their meet is the
meet of their greatest shared lower bounds. The involutions agree on
$S$ and reverse the order on the union. Thus joins exist and the OL
axioms hold. Every comparable pair lies on a common side, which gives
orthomodularity. When $S$ is finite, take the join of all its elements
below the given point, a nonempty set since $0\in S$.
\end{proof}

The following is Harding's coatom extension
\cite[Lemma~5.2]{H}, applied to finitely many elements. We include
the argument in the present notation.

\begin{lemma}\label{lem:atoms}
If $x_1,\ldots,x_n$ lie in a nontrivial OML $K$, there is a bounded
embedding $K\emb L$ such that each $x_i$ is a bound or a join of at most two
proper atoms of $L$.
\end{lemma}
\begin{proof}
Let $x$ be proper and not an atom. Paste $\two^2\times[0,x']$ to $K$ along
$\two\times[0,x']$ using the bounds in $\two^2$ and the map
\[
              (0,t)\maps t,\qquad (1,t)\maps x\vee t
\]
into $K$. This is an embedding by \eqref{eq:cut}, with image
$[0,x']\cup[x,1]$. For $y\in K$ the greatest shared lower bound
has second coordinate $x'\wedge y$ and first coordinate $1$ just
when $x\le y$. On the product side replace a proper first coordinate
by zero. A point of the product outside the overlap can be below a
point of $K$ only through a shared point with first coordinate $1$.
The latter is above $x$, so the point of $K$ is itself shared.
Duality excludes comparisons in the opposite direction outside the
overlap. Thus \lem{lem:paste} applies.

For the two atoms $p,q$ of $\two^2$, the elements $(p,0),(q,0)$
are atoms in the union and have join $x$. An atom of $K$ remains an
atom, since a new point below it would force $x$ below it, whereas $x$ is
nonzero and not an atom. Treat the elements $x_i$ in order, omitting those that are
bounds or atoms when their turn comes. The atoms chosen earlier persist,
so all the joins remain valid.
\end{proof}

\subsection{A 64-element OML for one prescribed atom}\label{sec:arm}
Let $J_0$ consist of the closed sets of the graph defined by the
following triangles.
Rows containing $i$ are used for both $i=0,1$.
\begin{equation}\label{eq:triangles}
\begin{gathered}
 (\uvec,a,b),\quad (\uvec,w,W),\quad (\uvec,X_i,L_i),\\
 (a,d,q),\quad (Z,W,K),\quad (A,w,I),\quad(F,K,G),\\
 (F,A,N),\quad(X_0,b^*,N),\quad
 (Y_i,H_i,q),\quad (X_i,H_i,R_i),\\
 (Y_i,L_{1-i},S_i),\quad (Z,R_i,P^*_i),\quad (Z,S_i,T_i).
\end{gathered}
\end{equation}
Differently named vertices are distinct. There are $31$ vertices and
$60$ edges, and there are no edges besides those of the $20$ triangles. An inspection
of \eqref{eq:triangles} shows that no two vertices have two common
neighbors. Equivalently, every cycle of triangles has length at least five.
Thus \lem{lem:blocks} applies and $J_0$ has $64$ elements.
Put $D=\uvec'$ and $P=q'$. Use $w,X_0,X_1$ and the vertices $F,Z,Y_0,Y_1$
together with $P$ in
\eqref{eq:edge}--\eqref{eq:Q} with just one index, suppressing it.

\begin{lemma}\label{lem:arm}
In $J_0$, the four triangles containing $\uvec$ generate a bounded
subalgebra $S\cong\MO_4\times\two$. The following statements hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $w,X_i\le D$, $Z\le w\vee D'$ and $Y_i\le P$.
\item $D\wedge P=a$, $X_0\le B$ and $Q(X_0)=D$.
\item If $v\le D$, $\uvec\le v$ or $v\le b'$, then $v\in S$.
\end{enumerate}
\end{lemma}
\begin{proof}
The closed sets below $D$ are $0,D$ and the eight neighbors
\[
              a,b,\quad w,W,\quad X_0,L_0,\quad X_1,L_1
\]
of $\uvec$. The involution $v\maps D\wedge v'$ exchanges each indicated pair.
Thus $[0,D]\cong\MO_4$, and \eqref{eq:cut} identifies $\Com(\uvec)$
with $[0,D]\times[0,\uvec]$. It is generated by the listed vertices and
$\uvec$, and it is the union of $[0,D]$ and its set of global
complements. Call it $S$. An element above $\uvec$ is the complement of an
element below $D$. The vertex $b$ lies in one triangle, so $b'=\{\uvec,a\}$
and the elements below $b'$ are $0,a,\uvec,b'$. This proves~(iii).

For (i), $w$ and $X_i$ are neighbors of $\uvec$, and $Y_i$ is a neighbor of
$q$. The only common neighbor of $w,\uvec$ is $W$, so $w\vee\uvec=W'$, and $Z$
is a neighbor of $W$.

For (ii), the common neighbor of $\uvec,q$ is $a$. We check
$X_0\le B$ through the adjunction \eqref{eq:adj}, passing to third
vertices. The common neighbor of $F,X_0$ is $N$, and that of $Z,F$ is $K$. Hence
\[
 \pi_{F'}X_0=A\le w',\qquad \pi_F X_0=F,\qquad
 \pi_{Z'}F=W\le w',\qquad \pi_Z F=Z .
\]
It remains to prove $Z\le C$, with $C$ as in \eqref{eq:cycle}. For $i=0,1$ the
common neighbors of the pairs $(X_i,Z)$, $(q,X_i)$, $(Y_i,Z)$ and
$(\uvec,Y_i)$ are $R_i,H_i,S_i,L_{1-i}$. Therefore
\begin{align*}
 \pi_{X_i}Z&=X_i,& \pi_P X_i&=Y_i,& \pi_{X_i'}Z&=H_i\le Y_i',\\
 \pi_{Y_i}Z&=Y_i,& \pi_D Y_i&=X_{1-i},& \pi_{Y_i'}Z&=L_{1-i}\le X_{1-i}'.
\end{align*}
The two rows give $Z\le A(X_i,Y_i;P)$ and $Z\le A(Y_i,X_{1-i};D)$.
Finally $w$ is adjacent to neither $X_i$, so
$\pi_wX_0=w$ and $\pi_{X_i}w=X_i$. The common neighbor of $X_0,X_1$ is
$\uvec$. Hence $Q(X_0)=X_0\vee X_1=\uvec'=D$.
\end{proof}

\subsection{Iterating the attachment}
Write $\boxplus$ for the horizontal sum of nontrivial OMLs, identifying
only the bounds, with meet zero and join one across proper elements
of different summands. Every comparable pair belongs to a summand,
so this is again an OML.

\begin{lemma}\label{lem:realize}
Given a finite list $(a_\alpha)_{\alpha\in\Lambda}$ of proper atoms of
a nontrivial OML $L$, there is an OML $N$ containing $L\times\two$
as a bounded subalgebra. In $N$ the entries of \sect{sec:several}
can be chosen with all their stated bounds so that
\begin{equation}\label{eq:real}
 D=(1,0),\qquad D\wedge P_\alpha=(a_\alpha,0),\qquad
              X_0\le B,\qquad Q(X_0)=D .
\end{equation}
\end{lemma}
\begin{proof}
Start with $H_0=(L\boxplus\MO_3)\times\two$. Put $\uvec=(0,1)$,
$D=\uvec'$ and name the three added pairs in the first coordinate
$w,W$, $X_0,L_0$, $X_1,L_1$, all with second coordinate zero.
Already $\pi_w X_0=w$, $\pi_{X_i}w=X_i$ and $X_0\vee X_1=D$,
which suffices for an empty list.

For $a_\alpha$ identify the $S$ of \lem{lem:arm} with the product
subalgebra in $H_0$ obtained from these three pairs and the fourth
pair $a_\alpha,a_\alpha'$ in $L$. In particular the vertices $a,b$
are identified with $(a_\alpha,0),(a_\alpha',0)$. Here $b$ is the
relative complement of $a$ under $D$, and $b'=(a_\alpha,1)$ is a
global complement.

We paste in a fresh copy of $J_0$ at each step. As induction
hypothesis every point above $\uvec$ in the current algebra belongs
to $H_0$. Suppose a new point $z\in J_0\setminus S$ lies below an
old point $y$ outside this $S$ through $s\in S$. We cannot have
$s\le D$, by \lem{lem:arm}(iii). Thus $s\ge\uvec$ in the product
$S$, so $y\in H_0$. Its first coordinate must lie in
$L\setminus\{0,1,a_\alpha,a_\alpha'\}$. Among the possible first
coordinates of $s$, the six added points are incomparable with this
coordinate of $y$, and $a_\alpha'$ is a coatom of $L$. Only $0$ and
$a_\alpha$ remain. But then $z\le s\le b'$, again impossible.
Complementation excludes the reverse comparison. Thus
\lem{lem:paste} applies, since $S$ is finite. By \lem{lem:arm}(iii)
no new point outside $S$ lies above $\uvec$, preserving the hypothesis.

Use $P,F,Z,Y_0,Y_1$ of this copy for the index $\alpha$. All
earlier operations are preserved. The same $X_0$ lies below
each $B_\alpha$, which proves \eqref{eq:real}.
\end{proof}
The list may contain an atom together with its orthocomplement if both
are atoms, and it may contain repetitions.

\section{Boolean subalgebras}\label{sec:boolean}
\subsection{Independence from one nonzero value}
For the next lemma write $\bar y$ for a finite tuple of variables and
$z$ for a further variable.

\begin{lemma}\label{lem:detect}
Let $\tau(\bar y;z)$ be a term with $\bar y=(y_1,\ldots,y_n)$. Suppose that
$\tau(\bar y;z)\co\tau(\bar y;r)$ and $\tau(\bar y;0)=0$ hold in all OMLs, and
that $\delta=\tau(\bar a;1)\ne0$ for some tuple $\bar a$ in an OML $M$.
Given an injection $\{1,\ldots,n\}\sqcup J\emb I$, let $\bar c$ and $z_j$
$(j\in J)$ be the corresponding free generators of $\FM(I)$. The
elements $\tau(\bar c;z_j)$ freely generate a Boolean subalgebra on~$J$.
\end{lemma}
\begin{proof}
Let $b_j=\tau(\bar c;z_j)$. They commute pairwise. Since $\Com(b_j)$ is a subalgebra
for each $j$, each $b_j$ commutes with the subalgebra $A$ they
generate. Applying the same argument to each $a\in A$ gives
$A\subseteq\Com(a)$. Thus in $A$ the map $x\maps a\wedge x$ is
$\pi_a$ and distributes over joins. It follows that $A$ is Boolean.

For any $\theta:J\to\two$, send $\bar c$ to $\bar a$ and each $z_j$ to
$\theta(j)$, interpreted as a bound of $M$. Send unused
generators to $0$. Freeness gives a homomorphism $f:\FM(I)\to M$.
For any expression $s$ in the $J$-indexed
variables, zero, meet and complement, we have
\[
  s(\theta)=1\ \Longrightarrow\ \delta\le f(s(b)),\qquad
  s(\theta)=0\ \Longrightarrow\ \delta\le f(s(b))'.
\]
Indeed, the base cases follow from $\tau(\bar a;0)=0$ and
$\tau(\bar a;1)=\delta$. In the
induction, a true meet uses both bounds and a false meet uses the
false factor. Complement interchanges the two conclusions.
Consequently equality of expressions at $b$ forces their equality
under every two-valued assignment.

Such expressions agree under every assignment in every Boolean
algebra. To see this, split the unit into the meets of literals
corresponding to all truth patterns on the finite union of their
variables. The expressions agree on each piece by distributivity.
Substitution therefore gives a well-defined homomorphism from $A$
to any Boolean algebra for any assignment to the $b_j$, and this
homomorphism is unique by generation. In particular the $b_j$ for
different indices are distinct.
\end{proof}

\subsection{A proof without a computer}\label{sec:first}
\begin{proposition}\label{prop:first}
For every infinite set $I$ the algebra $\FM(I)$ contains a free Boolean
subalgebra on $I$.
\end{proposition}
\begin{proof}
In the construction of \prop{prop:uniform} use variables for the
entries, with the bounds imposed as in \sect{sec:several}. The four
entries $D,\widehat w,\widehat X_0,\widehat X_1$ and five entries for each
of the three indices give a term $\tau(\bar y;z)$ with $19$ fixed letters.
\prop{prop:uniform} supplies the two identities required in \lem{lem:detect}.

Apply \lem{lem:realize} to the OML $M_0$ of \lem{lem:base} and its atoms
$\bar e,\bar f,\bar c$, in the order of the indices. In the resulting algebra $N$ the
second coordinates of the three arguments of the gap are zero, and
therefore $g=(\gp(\bar e,\bar f,\bar c),0)=(\bar g,0)$. As $X_0\le B$ and $Q(X_0)=D$,
\prop{prop:uniform} gives $\tau(1)=(\bar g,0)\ne0$.
An infinite set $I$ admits an injection $\{1,\ldots,19\}\sqcup I\emb I$.
Now \lem{lem:detect} applies with $J=I$.
\end{proof}
Here $N$ has $2(32+6)+3(64-20)=208$ elements. The number of fixed
letters is immaterial for this argument. We next reduce it to three and give
one explicit formula.

\subsection{The substitution}\label{sec:sub}
The following formulas specify the term in \thm{thm:C} without
a choice of an embedding between free algebras. Take arbitrary
$u,v,\rho$ and put
\begin{equation}\label{eq:triple}
\begin{gathered}
 w=(u\vee v)',\qquad b=(w\vee\rho)',\qquad
 X_0=\bigl(\pi_{u'}\rho\vee(v\vee\rho)'\bigr)',\\
 D=w\vee X_0,\qquad W=w'\wedge D,\qquad \ell=X_0'\wedge D .
\end{gathered}
\end{equation}
Use $\Lambda=\{\mathrm e,\mathrm f,\mathrm c\}$ and
$(a_{\mathrm e},a_{\mathrm f},a_{\mathrm c})=(u,v,b)$.
For each $\alpha\in\Lambda$ define
\begin{equation}\label{eq:coeff}
\begin{aligned}
 F_\alpha&=\pi_{a_\alpha'}X_0,&
 Z_\alpha&=\pi_{W'}F_\alpha,& H_\alpha&=\pi_{X_0'}Z_\alpha,\\
 Y_{\alpha1}&=\pi_{\ell'}Z_\alpha,&
 P_\alpha&=H_\alpha\vee Y_{\alpha1},&
 Y_{\alpha0}&=H_\alpha'\wedge P_\alpha .
\end{aligned}
\end{equation}
Take $X_1=\pi_DY_{\mathrm e0}$. We have $w,X_i\le D$,
$Y_{\alpha i}\le P_\alpha$ and $Z_\alpha\le W'=w\vee D'$.
Thus the nineteen entries $D,w,X_0,X_1$ and
$(P_\alpha,F_\alpha,Z_\alpha,Y_{\alpha0},Y_{\alpha1})_{\alpha\in\Lambda}$
can be used in \eqref{eq:edge}--\eqref{eq:Q}. With $B,Q$ as there, let
\begin{equation}\label{eq:term}
 \boxed{\displaystyle t(u,v,\rho;z)=
   \gp(D\wedge P_{\mathrm e},\,D\wedge P_{\mathrm f},\,D\wedge P_{\mathrm c})
   \wedge Q(z\wedge B).}
\end{equation}
\begin{proof}[Proof of \thm{thm:C}\textup{(i)}]
The three properties are those of \prop{prop:uniform}.
Only $s_0(z\wedge B)$ and $s_1(z\wedge B)$ in \eqref{eq:Q}
contain $z$. Each uses it once through meets and joins with
expressions independent of $z$. Thus both occurrences are positive,
even if joins are expanded by De Morgan's law.
\end{proof}

\subsection{A graph for three fixed letters}\label{sec:witness}
The evaluation of \eqref{eq:term} takes place in a finite OML $M$ given by a graph as in
\sect{sec:triangles}. List a pair for an edge
and a triple for all three edges of a triangle. Start with the vertices and
triangles of \eqref{eq:base}.
Add six new vertices in the three adjacent pairs
\[
           wW,\qquad X_0L_0,\qquad X_1L_1,
\]
and join a new vertex $\uvec$ to each of the preceding $21$ vertices.

For each $\alpha=\mathrm e,\mathrm f,\mathrm c$ let $\bar\alpha$ be the
corresponding vertex $\bar e,\bar f,\bar c$. Add the following six triples
and five further triples for each $i=0,1$.
\begin{equation}\label{eq:big}
 \begin{gathered}
 \bar\alpha\,d_\alpha q_\alpha,\qquad Z_\alpha W K_\alpha,\qquad
 A_\alpha w I_\alpha,\qquad F_\alpha K_\alpha G_\alpha,\qquad
 F_\alpha A_\alpha N_\alpha,\qquad X_0 b^*_\alpha N_\alpha,\\
 Y_{\alpha i} H_{\alpha i} q_\alpha,\qquad
 X_i H_{\alpha i} R_{\alpha i},\qquad
 Y_{\alpha i} L_{1-i} S_{\alpha i},\qquad
 Z_\alpha R_{\alpha i} P^*_{\alpha i},\qquad
 Z_\alpha S_{\alpha i} T_{\alpha i}.
 \end{gathered}
\end{equation}
Every name with an $\alpha$ subscript is new to that group.
Use four final vertices $\rho,p_0,p_1,p_2$ to add three triples
\[
   \boxed{\quad \rho F_{\mathrm e}p_0,\qquad
             \rho N_{\mathrm f}p_1,\qquad
             \rho A_{\mathrm c}p_2.\quad}
\]
All differently named vertices are distinct and
there are no other edges. This gives $15+6+1+3\cdot22+4=92$ vertices and $201$ edges.
Up to the names of indices, \eqref{eq:big} repeats the triangles of
\eqref{eq:triangles} that do not contain $\uvec$. Without
the last four vertices the graph describes the atoms of the algebra $N$ of
\prop{prop:first}, whose $208$ elements are the closed sets. The last step adds the
letter from which the other values are recovered.

The OL of closed sets of a finite graph is orthomodular if and only if every closed set
$S$ satisfies $S=R^{**}$ for each maximal set $R$ of pairwise adjacent
vertices in $S$ \cite{Dac}, \cite[Theorem~3.3]{Jen}. There are $216$ closed
sets, among them all singletons, and $388$ pairs $(S,R)$ to be tested.
A computer verifies all of them, and it also verifies
the orthomodular law directly on the $1\,203$ pairs $S\subseteq R$ of closed
sets. Closed sets are found as intersections of
neighborhoods, processing one vertex at a time, so that by induction none is missed.
The algebras $M_0$ and $J_0$ pass the same tests.
\begin{center}
\begin{tabular}{@{}lrrrrr@{}}\toprule
Algebra & Vertices & Edges & Closed sets & $S\subseteq R$ & Pairs $(S,R)$\\
\midrule
$M_0$, \lem{lem:base} & 15 & 24 & 32 & 141 & 48\\
$J_0$, \sect{sec:arm} & 31 & 60 & 64 & 309 & 112\\
$M$, this section & 92 & 201 & 216 & $1\,203$ & 388\\
\bottomrule
\end{tabular}
\end{center}
Among the facts used for Theorems~\ref{thm:A}--\ref{thm:C}, orthomodularity
of $M$ is the only one whose proof relies on a computer.

\subsection{Values at the endpoints}
\begin{proof}[Proof of \thm{thm:C}\textup{(ii)}]
Choose the three vertices
\[
         (u,v,\rho)=(A_{\mathrm e},A_{\mathrm f},\rho).
\]
The last symbol denotes the vertex used in all three final triples.
Put $h(a,b)=a'\wedge b'$. This operation takes common neighbors
of the union, and $h(a,h(a,b))=\pi_{a'}b$. In the following
calculation every name from the graph denotes its singleton.
\[
\begin{aligned}
 h(u,v)&=w,& h(w,\rho)&=A_{\mathrm c},\\
 h(u,\rho)&=F_{\mathrm e},& h(v,\rho)&=N_{\mathrm f},\\
 h(u,F_{\mathrm e})&=N_{\mathrm e},&
 h(N_{\mathrm e},N_{\mathrm f})&=X_0,\\
 h(w,X_0)&=\uvec,& h(w,\uvec)&=W,\qquad h(X_0,\uvec)=L_0.
\end{aligned}
\]
Thus $D=\uvec'$ and $\ell=L_0$. For each $\alpha$, we have
$a_\alpha=A_\alpha$. The remaining calculations in \eqref{eq:coeff} give
\[
\begin{aligned}
 \pi_{A_\alpha'}X_0&=F_\alpha,&
 \pi_{W'}F_\alpha&=Z_\alpha,&
 \pi_{X_0'}Z_\alpha&=H_{\alpha0},\\
 \pi_{L_0'}Z_\alpha&=Y_{\alpha1},&
 h(H_{\alpha0},Y_{\alpha1})&=q_\alpha,&
 h(H_{\alpha0},q_\alpha)&=Y_{\alpha0}.
\end{aligned}
\]
In particular $P_\alpha=q_\alpha'$ and $\pi_DY_{\mathrm e0}=X_1$.
All nineteen entries are therefore those named in the graph.

The common neighbors used in the proof of \lem{lem:arm}(ii) are the same in the
present graph for each index $\alpha$. That proof gives
\[
 D\wedge P_\alpha=\bar\alpha,\qquad X_0\le B_\alpha,\qquad Q(X_0)=X_0\vee X_1=D .
\]
Hence $X_0\le B$ and $t(u,v,\rho;1)=\gp(\bar e,\bar f,\bar c)$ by \prop{prop:uniform}.
In the calculation of \lem{lem:base} each set of common neighbors now
also contains $\uvec$, and intersecting with the next neighborhood removes it. The
values $x=\bar x$, $y=\bar y$ and $T=0$ are unchanged, and so is the gap. We obtain
\[
      \boxed{\quad t(u,v,\rho;0)=0,\qquad t(u,v,\rho;1)=\bar g\ne0.\quad}
\]
By the universal property, the homomorphism from $\FM(3)$ sending
the generators to the chosen vertices preserves every step of the
calculation. Thus the endpoints differ already in $\FM(3)$.
\end{proof}

A complete evaluation by computer gives $B=X_0$. As $X_0$ is an atom, $z\wedge B$
is either zero or $B$. Exactly $16$ of the $216$ closed sets contain
$X_0$. Thus $200$ inputs give $0$ and $16$ give $\bar g$.
In fact $M$ is generated by the three chosen vertices.
Starting with the three singletons, repeatedly adjoin the complements
and pairwise intersections until the collection is unchanged.
This gives $216$ elements.
Replacing any one of $u,v,\rho$ by $0$, while keeping the other two
unchanged, gives $t(1)=0$. Thus each fixed letter is essential to
this formula. These finite calculations supply no universal assertion.
The compatibility identity was proved before choosing the graph.

\begin{proof}[Proof of \thm{thm:C}\textup{(iii)} and its consequences]
Part~(i) and the evaluation in $M$ are the hypotheses of
\lem{lem:detect} with $n=3$. This proves~(iii).
For infinite $I$, choose a countably infinite subset and shift its
enumeration forward three places, fixing all other indices. This
provides the injection for $J=I$. Conversely, finite terms on an
at most countable alphabet form an at most countable set. Their
quotient $\FM(I)$ thus has no uncountable subset at these ranks.
For a specific positive instance take $I=\two^{\nn}$, uncountable
by the diagonal argument.
\end{proof}

\subsection{Commutants of a six-element subalgebra}
Equation~\eqref{eq:term} witnesses both parts of \eqref{eq:criterion}.
A different approach to the third question of \cite{HW} considers the class
of all commutants
$\bigcap_{h\in\mathcal M}\Com(h)$, where $\mathcal M$ is a bounded copy of $\MO_2$ in an
OML. A term whose values always commute, as in the first part
of~\eqref{eq:criterion}, is constant in its moving input on every member of
this class \cite[Theorem~9.1]{Mov}. If the class separated all distinct
elements of the free OMLs, no term as in~\eqref{eq:criterion} could exist and the answer would be
negative. This is the first alternative in \cite[Problem~7.3, p.~24]{Survey}.
The second is an identity that holds in the class and fails in some OML.
The gap provides it.

\begin{corollary}\label{cor:central}
If $\mathcal M$ is a bounded copy of $\MO_2$ in an OML, its commutant
$\bigcap_{h\in\mathcal M}\Com(h)$ satisfies $\gp(e,f,c)=0$ identically.
The class of these commutants does not separate all distinct elements
of $\FM(3)$.
\end{corollary}
\begin{proof}
Take atoms $p,r$ from different complementary pairs of $\mathcal M$.
For $e,f,c$ in the commutant, apply the vanishing assertion of
\lem{lem:gap} with $p,r$ and with $p',r$. All four required
meets are zero. Since $p\co g$, we obtain $g=0$.
By \lem{lem:base} the elements $\gp(e,f,c)$ and
zero differ at the free generators of $\FM(3)$.
\end{proof}
Failure of this separation condition alone would not supply a
nonconstant moving polynomial. The projection cycles ensure the
universal compatibility, and the endpoint calculation survives the
cut by the gap.

\section{Embeddings in a free OML}\label{sec:om}
\subsection{Preserving distinctions in a solution}
We return to the construction in \sect{sec:extension}.
Its purpose is now to preserve a possibly infinite family of distinctions
while imposing only finitely many equations.

\begin{theorem}\label{thm:diagram}
Let $\mathcal R$ be a finite system of term equations in $n<\infty$
variables. Let $x=(x_1,\ldots,x_n)$ be a solution in a nontrivial OML $K$, and let
$\theta=(\theta_1,\ldots,\theta_n)$ be a solution in $\two$. For every $I$ with $\abs I\ge3$
there is a solution $y$ in $\FM(I)$ such that for all terms $\varphi,\psi$
in the given variables,
\begin{equation}\label{eq:reflect}
                \varphi(y)=\psi(y)\quad\Longrightarrow\quad \varphi(x)=\psi(x).
\end{equation}
\end{theorem}
\begin{proof}
We first construct $y$ in a free OML $\mathbf F$ of finite rank.

\smallskip\noindent\emph{Choosing the coefficients.}
By \lem{lem:atoms} embed $K$ into an OML $L$ and express all $x_i$
by terms in a finite family of proper atoms $a_\alpha$ of $L$.
Apply \lem{lem:realize} to this family. Let $\mathbf F$ have one free generator for
each unrestricted entry in \sect{sec:several}, and let $f:\mathbf F\to N$ send the entries to the values in
\eqref{eq:real}.
We write $D,w,X_i,P_\alpha,\ldots$ also for the terms in $\mathbf F$ with
the bounds imposed as in \sect{sec:several}. Their $f$-images
are the designated values in $N$ since these already satisfy the
bounds. Set $b=X_0\wedge B$ in $\mathbf F$. Since $X_0\le B$ holds in $N$,
\begin{equation}\label{eq:fb}
       f(b)=f(X_0),\qquad f(Q(b))=f(D)=(1,0).
\end{equation}

Express $x_i$ using $0,\wedge,{}'$ and the $a_\alpha$. In that
expression replace $a_\alpha$ by $D\wedge P_\alpha$, keep zero and
meet, and replace complement by $z\maps D\wedge z'$. Call the result
$\xi_i\in\mathbf F$. By the product operations on $L\times\two$ and
\eqref{eq:real},
\begin{equation}\label{eq:ti}
 f(\xi_i)=(x_i,0),\qquad \xi_i\co Q(c)\quad\text{for every }c\le b .
\end{equation}
For compatibility, \lem{lem:cycle} puts $D\wedge P_\alpha$ and $D$
in the commutant of $Q(c)$, which is a subalgebra.

\smallskip\noindent\emph{Imposing the equations.}
For each equation $\sigma=\tau$ take the two values $\hat\sigma=\sigma(\xi)$,
$\hat\tau=\tau(\xi)$ using the \emph{global} operations of $\mathbf F$. Put
\[
 E=\bigwedge_{(\sigma=\tau)\in\mathcal R}
                  \bigl(G_{\hat\sigma}(\hat\tau)\wedge G_{\hat\tau}(\hat\sigma)\bigr).
\]
When $p$ commutes with both $\hat\sigma$ and $\hat\tau$, adjunction gives
\begin{equation}\label{eq:tests}
 p\le G_{\hat\sigma}(\hat\tau)\wedge G_{\hat\tau}(\hat\sigma)
        \quad\Longleftrightarrow\quad p\wedge\hat\sigma=p\wedge\hat\tau .
\end{equation}
Indeed the inequalities on the right after adjunction are
$p\wedge\hat\sigma\le\hat\tau$ and $p\wedge\hat\tau\le\hat\sigma$. Choose
\begin{equation}\label{eq:shrink}
    c=b\wedge G_w(G_{X_0}E)\wedge G_w(G_{X_1}E),
             \qquad q=Q(c).
\end{equation}
Then $s_i(c)\le E$ for $i=0,1$, so $q\le E$. All the $\hat\sigma,\hat\tau$ commute
with $q$ by \eqref{eq:ti}. It follows from \eqref{eq:tests} and the
homomorphism in \eqref{eq:cut} that $(q\wedge\xi_i)_i$ is a solution
in $[0,q]$.

In $N$, $f(\hat\sigma),f(\hat\tau)$ lie in $L\times\two$, where they agree in
the first coordinate because $x$ solves $\mathcal R$. They commute
with $(1,0)$, so \eqref{eq:tests} gives $(1,0)\le f(E)$. Thus
$f(s_i(b))\le f(Q(b))=(1,0)\le f(E)$ for both indices. Applying
adjunction in reverse to \eqref{eq:shrink} gives
$f(c)=f(b)$ and $f(q)=(1,0)$. In particular $0<q<1$. For any term
$\varphi$, its relative value in $[0,q]$ at the interval solution maps to
$(\varphi(x),0)$ under $f$, by \eqref{eq:ti} and the cut. This proves
\eqref{eq:reflect} in the interval.

\smallskip\noindent\emph{Restoring the unit.}
Use the embedding
\begin{equation}\label{eq:restore}
 [0,q]\times\two\emb\mathbf F,\qquad
       (z,\eta)\longmapsto z\vee(\eta\,q'),
       \qquad 0\,q'=0,\quad 1\,q'=q' .
\end{equation}
This is \eqref{eq:cut} restricted to the bounds of the second factor.
The use of a two-valued homomorphism to supply this coordinate also
occurs in the proof of \cite[Proposition~3.1]{BR}.
Pair $q\wedge\xi_i$ with $\theta_i$ and use \eqref{eq:restore}.
The product solves every equation in both coordinates. Its first
coordinate retains \eqref{eq:reflect}.

Finally $\mathbf F$ embeds by generator inclusion into $\FM(\nn)$, which
embeds into $\FM(3)$ by Harding \cite[Theorem~6.3]{H}.
Choose three generators in $I$ and include $\FM(3)$ in $\FM(I)$.
All equalities and distinctions persist.
\end{proof}

\subsection{Finite presentations and the finite case}
\begin{proof}[Proof of \thm{thm:A} for OMLs of rank at least three]
Every free OML maps to $\two$ by sending all generators to zero.
Restricting this map proves necessity. Conversely let $x$ be a
finite tuple presenting $K$ by the finite relations $\mathcal R$.
A homomorphism $K\to\two$ guarantees nontriviality and gives the
solution $\theta$ of \thm{thm:diagram}. Its conclusion induces
a homomorphism $K\to\FM(I)$ by the presentation. Every element of
$K$ is a term in $x$, so \eqref{eq:reflect} proves injectivity.

A finite OML has a finite presentation. Take one variable $v_a$ for
each element and all equations
\[
          v_0=0,\qquad v_{a'}=v_a',\qquad
          v_{a\wedge b}=v_a\wedge v_b .
\]
An assignment satisfying these equations is exactly a homomorphism
from $K$. Now let $\chi:K\to\two$ be such a homomorphism into $\two$,
and put $p=\bigvee\{a:\chi(a)=0\}$. By finiteness $\chi(p)=0$.
Each $x\in K$ satisfies $x\le p$ if $\chi(x)=0$ and $p'\le x$
otherwise, by applying the former observation to $x'$. Thus
\[
                    x=(p\wedge x)\vee(\chi(x)\,p').
\]
It follows that \eqref{eq:restore}, with $p$ in place of $q$, is an
isomorphism onto $K$. This includes $p=0$. Conversely the second
projection $M\times\two\to\two$ always suffices.
\end{proof}

\subsection{The word problem}
Fix a finite presentation of an OML $K$ in the generators $x$. Its word
problem asks, for two terms $\varphi,\psi$, whether $\varphi(x)=\psi(x)$ in $K$.

\begin{corollary}\label{cor:word}
Let $K$ be a finitely presented OML. Then $K\times\two$ is finitely
presented and embeds in $\FM(3)$. The word problem of $K$ is many-one
reducible to that of $\FM(3)$. In particular the latter is
undecidable.
\end{corollary}
\begin{proof}
Let $x_1,\ldots,x_n$ and $\mathcal R$ present $K$. Present an algebra by
$x_1,\ldots,x_n,e$ and the relations
\[
  x_i\le e,\qquad e\wedge\sigma(x)=e\wedge\tau(x)
  \quad\bigl((\sigma=\tau)\in\mathcal R\bigr).
\]
The elements $(x_i,0)$ and $(1,0)$ of $K\times\two$ satisfy them and generate
$K\times\two$. Let $y_1,\ldots,y_n,p$ satisfy the relations in an OML $L$. All $y_i$
lie in $\Com(p)$, and by \eqref{eq:cut} the relations say that $y$ solves
$\mathcal R$ in the interval $[0,p]$. This gives a homomorphism
$K\to[0,p]$, and with the unique homomorphism $\two\to[0,p']$ we obtain
\[
   K\times\two\to[0,p]\times[0,p']\cong\Com(p)\subseteq L .
\]
Intervals may be trivial here. Thus $K\times\two$ has the stated presentation.
The second projection and \thm{thm:A} give an embedding
$j:K\times\two\to\FM(3)$. Fix terms in three variables for the elements $\hat x_i=j(x_i,0)$ and
$\hat e=j(1,0)$. Then
\[
 \varphi(x)=\psi(x)\text{ in }K\quad\Longleftrightarrow\quad
 \hat e\wedge\varphi(\hat x)=\hat e\wedge\psi(\hat x)\text{ in }\FM(3),
\]
since the first coordinate of $(1,0)\wedge\varphi((x_i,0)_i)$ is
$\varphi(x)$ and the second is zero. Substitution of the fixed terms is computable.

For the last assertion take the OML with three generators, one relation and
undecidable word problem constructed in \cite{OneRel}.
\end{proof}
The undecidability in rank three is \cite[Corollary~11.3]{Word}. The
corollary adds that no finitely presented OML has a harder word
problem than $\FM(3)$. Since equational derivations can be enumerated,
that problem is computably enumerable.

\subsection{Embedding without projectivity}
In \thm{thm:ol} a finite OL embeds in a free OL exactly when it is
projective. The corresponding equivalence fails for OMLs.

\begin{proposition}\label{prop:nonproj}
The OML $\MO_3\times\two$ with $16$ elements embeds in $\FM(3)$ but is not
projective with respect to surjective homomorphisms of OMLs. Every OML with fewer
than $16$ elements that embeds in a free OML is projective.
\end{proposition}
\begin{proof}
The embedding is given by \thm{thm:A}. Suppose that $\MO_3\times\two$ is
projective. Let $R$ be a modular ortholattice and let $\varphi:R\to\MO_3$ be onto.
Then $\varphi\times\mathrm{id}$ maps $R\times\two$ onto $\MO_3\times\two$ and has a
right inverse $j$. Since $j$ preserves the second coordinate,
$j(1,0)=(m,0)$ for some $m\in R$. Restricting $j$ to the elements below
$(1,0)$ gives a homomorphism $\MO_3\to[0,m]$ whose composition with
$\varphi$ is the identity. By definition $\MO_3$ would then be sectionally projective
in the variety of modular ortholattices. This contradicts
\cite[Theorem~5.5]{BR}.

A finite OML that embeds in some free OML embeds in one of rank at least three. With fewer
than $16$ elements it is therefore $M\times\two$ with $\abs M<8$, by \thm{thm:A}. A chain with four elements in a finite OML lies in a Boolean
subalgebra with at least eight elements. Hence $M$ has height at most two, and $M$ is trivial, $\two$,
$\two^2$ or $\MO_2$. In the first three cases the product is a finite nontrivial Boolean
algebra, which is projective by \cite[Theorem~2.2]{BR}. In the last case
$\MO_2\times\two$ is a retract of $\MO_2\times\two^4$, through the
inclusion of $\two$ as the bounds of $\two^4$ and a coordinate map
$\two^4\to\two$. The larger algebra is $\FM(2)$ by \prop{prop:two} below. A retract of a
free algebra is projective.
\end{proof}

\subsection{Two generators}
We include the argument for the known ambient algebra
\cite{Ber}, \cite[(1.2)]{BK}, \cite[Theorem~4.5]{HW} to make clear what is used
in listing its subalgebras.

\begin{proposition}\label{prop:two}
The free OML on two generators is $\two^4\times\MO_2$.
Its finite subalgebras are exactly those in the rank-two OML entry of
\thm{thm:A}.
\end{proposition}
\begin{proof}
For elements $x,y$ in an arbitrary OML put
\[
 d=(x\wedge y)\vee(x\wedge y')\vee(x'\wedge y)\vee(x'\wedge y').
\]
Both $x,y$ commute with $d$ since they commute with each of the four
summands. The summands are pairwise orthogonal with join $d$. Thus
the map from $\two^4$ into $[0,d]$ sending its four atoms to the
indicated summands is a homomorphism. Indeed disjoint sums are
orthogonal, so complementary subsets give relative complements,
and unions give joins. It sends the two coordinate events on the
four truth patterns to $d\wedge x,d\wedge y$.

On $d'$ all four signed meets of the cuts vanish, by
\eqref{eq:cut}. Their dual joins are therefore $d'$.
Thus the assignment of two atoms of $\MO_2$ from different pairs
to $d'\wedge x,d'\wedge y$ extends to a homomorphism into $[0,d']$.
Here a zero interval is permitted. Combining these homomorphisms
by \eqref{eq:cut} sends the indicated pair in $\two^4\times\MO_2$
to $x,y$. In the product itself the four meets give the four Boolean
atoms paired with zero. Their join is $(1,0)$ and its complement
is $(0,1)$. Cutting the two generators by these elements generates
each factor on its own coordinate. Hence the pair generates the
whole product, which proves freeness.

Let $K$ be a bounded subalgebra. If the projection to $\MO_2$
is proper, it lies in a four-element Boolean block. Thus $K$ lies
in $\two^4\times\two^2$. Otherwise choose $x,y\in K$ projecting to
atoms of different pairs. The term $d$ gives $(1,0)\in K$.
Cutting by it and its complement and taking joins shows that
$K$ is the product of its projections.

A bounded subalgebra of $\two^n$ corresponds to a partition of
its $n$ atoms. Indeed its own atoms are nonempty disjoint subsets
covering all $n$ atoms, and the unions of these subsets recover
the subalgebra. All partitions occur. This proves both necessity
and sufficiency in the rank-two list.
\end{proof}

For completeness let $S(n,r)$ be a Stirling number of the second kind.
The two Boolean subalgebras with six atoms intersect in one with
five atoms, since the two blocks of $\MO_2$ intersect in the bounds.
The numbers of actual subalgebras of types $\two^r$ and
$\MO_2\times\two^r$ are respectively
\[
                    2S(6,r)-S(5,r),\qquad S(4,r).
\]
These sum to $354$ Boolean and $15$ non-Boolean subalgebras.
Together with \sect{sec:complements}, this completes \thm{thm:A}.

\section{Scope of the results}\label{sec:scope}
A finite algebra generated by $n$ elements is a quotient of the
free algebra on $n$ generators. This gives no embedding criterion.
For instance, $\MO_2$ is a quotient of $\FM(2)$ by projection.
It has no homomorphism to $\two$, since choosing one atom of each
pair with value one contradicts preservation of their meet.
It therefore embeds in no free OML. Similarly the four-atom Boolean
algebra is generated by two elements but fails \eqref{eq:W}, so
it embeds in no free OL.

For finite OLs \thm{thm:ol} also yields a retraction from a finite-rank
free algebra. The OML proof yields a bounded embedding.
In \thm{thm:diagram} the separating map $f$ takes values in an
extension. There is no resulting retraction onto the given solution,
and by \prop{prop:nonproj} there cannot be one in general. Among Boolean
algebras, those that are nontrivial and at most countable are projective
in the variety of all OMLs \cite[Theorem~2.2]{BR}, and no uncountable
one is \cite{BRb}. See also \cite[Theorem~9.15]{BH}.
Consequently the uncountable Boolean subalgebras in \thm{thm:C}
cannot be retracts of the free OML.

The finite presentation hypothesis in \thm{thm:A} enters through the
finite meet $E$ of equation tests and the finite list of parameters.
We draw no conclusion for an arbitrary finitely generated OML with
infinitely many defining relations. Similarly, \thm{thm:C} concerns
absolute free OMLs. When the compatibility identity in \eqref{eq:criterion} holds under
every assignment in every Hilbert lattice, the term is independent
of its moving input on all Hilbert lattices \cite[Theorem~3.1]{Mov}.

In the monotone case three fixed places are necessary by
\cite[Corollary~3.2]{Mov}. More explicitly, with two fixed letters
the endpoint identity holds in Hilbert lattices and so in all OMLs,
since $\FM(2)$ embeds there. In the product of \prop{prop:two} use
four coordinate lines in a real four-space for the Boolean factor
and two distinct nonorthogonal lines and their orthogonal lines in a
separate real plane for $\MO_2$. Orthogonal direct sum gives the
embedding. Equal endpoints force constancy for any monotone term.
Whether two fixed places suffice without monotonicity, and how small
a finite witness to the displayed term can be, are separate
questions. The construction gives an upper bound of $216$ for the
latter problem.

Apart from attributions, results of \cite{Mov} and \cite{Survey} are used only in
these comments and in the discussion of commutants. The proofs of
Theorems~\ref{thm:A}--\ref{thm:C} do not depend on them. The example with an undecidable word
problem in Corollary~\ref{cor:word} is quoted from \cite{OneRel}.

\appendix
\section{Guide to the formal proofs and finite checks}\label{sec:verification}
The supplement contains two separate Lean~4.19.0 developments using
the standard distribution. They share names, so each is built in
its own directory. The file \id{verify.py} runs the checks from source.
Both developments construct free objects from syntax and prove
extension and uniqueness for arbitrary assignments. The Boolean
assertions concern the subalgebra generated by the indicated family,
including the universal property for maps to any Boolean algebra.

\subsection{The combined statements}
In \id{joint/Problem4.lean}, \id{P4.problem4} combines the finite
classifications, the complement statements, the uncountability
criterion, free Boolean generators at every infinite rank and the
example on binary sequences. The generator types for OLs and OMLs are
independent. The companion check \id{Review.asWritten} in
\id{joint/Independent.lean} uses a predicate on the free OML closed
under the bounds, complement, meet and join. It tests distributivity
and the absence of an injection of that subset into $\nn$.

For OLs, \id{FOL4.Independent.graph_test} gives condition~(4) of
\thm{thm:ol} in both directions at rank at least two.
\id{FOL4.ol_problem} includes the complement counterexample.
\id{FOL4.lattice_laws} proves the necessity of both semidistributive
laws and \eqref{eq:W}. Their sufficiency via Nation's theorem is a
paper argument. The declarations \id{FOL4.projective_iff} and
\id{FOL4.pair_retract} cover projectivity and the retraction using
one letter per proper orthocomplementary pair.
For OMLs, \id{P4.diagrams}, \id{P4.presented_iff},
\id{P4.two_iff_factor} and \id{P4.all_ranks} cover the transfer,
presentation, finite factorization and rank statements. The formal
presentation requires the extension property into the target
universe, supplied by an ordinary finite presentation. The formal
rank reduction for diagrams represents a finite list in a subalgebra
generated by three elements of an extension. The paper uses the
countable embedding instead. The known rank results in
\cite[Theorem~4.5]{HW} are also proved in \id{P4.theorem4_5}.

The formal proofs follow the first version of this paper in some details.
They split an atom whose orthocomplement is an atom, which \lem{lem:realize}
shows to be unnecessary, and they check the 64-element table of
\sect{sec:arm} instead of using \lem{lem:blocks}.
The combined proof uses a different nonzero evaluation, obtained by
three attachments to a product built from the 64-element OML.
The size there is $2(64+6)+3(64-20)=272$, whereas \prop{prop:first} has $208$.
The explicit four-variable formula and the 216-element witness
of this paper are checked in the second development.

\subsection{Statements without a formal proof}
The following have proofs in the article but no corresponding Lean declaration. They are \lem{lem:blocks},
\lem{lem:base} and the $208$-element evaluation in \prop{prop:first},
Corollaries~\ref{cor:word} and~\ref{cor:central},
Propositions~\ref{prop:twelve} and~\ref{prop:nonproj}, and the use of
Nation's theorem in \thm{thm:ol}. The minimality in \prop{prop:twelve} rests on an
enumeration in Python. The conclusion of \prop{prop:first}
is contained in \id{P4.problem4}.

\subsection{The displayed term}
In \id{term/Projection.lean}, \id{P4.Projection.single_term}
places the term quantifier before all OMLs, index sets and injections.
The term \id{P4.Direct.literal} is written using zero, meet and
complement. The lemmas \id{P4.Projection.literal} and
\id{P4.Projection.fits} identify the projection formulas and the
bounds in \sect{sec:sub}. The number of positive and negative
occurrences is $(2,0)$ by \id{P4.Direct.two_positive}.
The universal properties of part~(i) of \thm{thm:C} are checked
in \id{P4.Direct.properties}. The explicit subset statement is
\id{P4.subset_iff}.

The table uses 92-bit masks. The masks for $A_{\mathrm e},A_{\mathrm f},
\rho,\bar g$ in its indexing are $1,2,2^{89},2^{71}$, respectively.
\id{P4.Table.all_rows} checks the finite operations by kernel
reduction. The theorems \id{P4.Table.witness_size},
\id{P4.Table.nonzero_val}, \id{P4.Table.generated} and
\id{P4.Table.essential} check cardinality, endpoint, generation and
dependence on each fixed letter. The last proof uses replacement by zero. The correspondence
between graph labels and table entries, the histogram of all inputs
and the enumeration of subalgebras at rank two are separate Python
checks. None is used to infer a universal identity from finite data.

\subsection{Trust and replay}
The dependency closures rooted at \id{Problem4} and \id{Projection}
contain $68$ and $20$ mathematical modules, respectively. The kernel replay scripts import the standard environment
afresh and replay $2\,594$ and $751$ safe project declarations,
including $1\,677$ and $483$ theorems. Compiler-generated unsafe or
partial auxiliaries are excluded from those counts. No additional
axiom is introduced in these safe declarations. The combined statement and the single-term
theorem report only \id{propext}, \id{Classical.choice} and
\id{Quot.sound}. The universal calculation in \id{P4.Direct.properties}
reports only \id{propext}. The supplement includes the build logs,
an alternative single-file build of the explicit term, and a
claim-by-claim index of the scope of these checks.

\subsection{Reproduction}
From the extracted supplement, with Python~3.10 or later and
Lean~4.19.0 on the path, run
\begin{center}
\texttt{python3 -B verify.py -{}-lean lean}
\end{center}
The script checks the digest of each listed file, compares the finite
calculations with their saved outputs and builds each proof in a fresh
directory. In particular \id{checks/certificates.py} enumerates closed
subsets in lectic order independently of the procedure in
\sect{sec:witness}. It compares every row, complement and index with
the packed Lean tables in the two developments. The file
\id{checks/revision.py} builds the graphs from the triangles printed in
Sections~\ref{sec:extension} and~\ref{sec:boolean}, tests
the hypotheses of \lem{lem:blocks} and Dacey's criterion, and
performs the enumeration for \prop{prop:twelve}. The file
\id{term/Standalone.lean} provides the explicit-term proof in a single
input for a separate run of Lean.

\phantomsection

\end{document}